\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\allowdisplaybreaks[2]
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[lemma]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\B}{B_{\mathrm{mag}}}
\newcommand{\Nm}{N_{\mathrm{mag}}}
\newcommand{\oa}{\mathcal A_{\mathrm{mag}}}
\newcommand{\dd}{\mathrm d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\scl}{\mathcal S}
\newcommand{\jfield}{\mathcal J}
\newcommand{\im}{\mathrm i}
\title{Sharp Dichotomy for Periodic Trajectories, Finite-Order Nondegeneracy, and Algebraic Integrability of Planar Magnetic Billiards}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 15, 2026; expanded December 25, 2026}
\hypersetup{pdftitle={Sharp Dichotomy for Periodic Trajectories, Finite-Order Nondegeneracy, and Algebraic Integrability of Planar Magnetic Billiards},pdfauthor={Qian Peng and Peiwei Wu}}
\begin{document}
\maketitle
\begin{abstract}
For every nonzero constant magnetic field and every even $q\ge4$,
there is a smooth planar billiard with an open set of regular collision states
of least period $q$. On convex or real-analytic tables the periodic
collision states have measure zero, as do the states of odd period or
period two on any smooth table. Simple connectivity suffices for
nullity at every $q<12$. We classify transverse formal reflection
identities. Beyond a computable return order depending only on $q$,
the osculating lines and circles already satisfy the cancellation rule
for an infinite-order return. For each even $q\ge4$ the possible
actions of these high-order returns over all smooth tables are exactly
$\pi m R_L$, $m=2,\ldots,q-2$, where $R_L$ is the Larmor radius. We characterize positive measure by
the density of contacts with fixed supports and construct positive-measure periodic
sets with empty interior. We also prove that a single invariant algebraic
divisor in the center plane forces an irreducible algebraic mirror with
a smooth real arc to be a line or a circle.
\end{abstract}

\section{Introduction}

Can a two-dimensional family of particles return to their initial
positions and velocities after the same number of reflections?
A disk containing a full Larmor circle illustrates why the question must
specify collisions. A particle on such a circle returns without ever
meeting the wall. We study the map $\B$ from one incoming collision
state to the next. Free circles are excluded from all periodic-set
assertions.

Fix unit speed and a constant nonzero magnetic field. Reverse the
orientation of the plane if necessary, so that the velocity turns
counterclockwise with angular speed $B>0$. Each free flight has
radius $R_L=1/B$. A regular itinerary has positive flight times, open
flight arcs in the table and transverse impacts on smooth boundary pieces.

Throughout, a table is a bounded connected open set
$\Omega=\operatorname{int}\overline\Omega$ in the plane. A regular boundary
point has a neighborhood in which the boundary is an embedded smooth
graph and the table lies on one side. Smooth means $C^\infty$ on a
single open neighborhood, unless finite regularity is specified.
For a piecewise smooth boundary we use only interiors of smooth pieces.
An analytic boundary is locally an embedded real-analytic graph at
\emph{every} point. A $q$-return is a fixed point of $\B^q$, with no
minimality requirement unless a least or primitive period is specified.
Absolute periodicity of infinite order means that all Taylor coefficients
of $\B^q-\id$ vanish at the periodic state. We also call this property
\emph{flatness of the return}. The order of a nonflat return is the least
positive degree of a nonzero coefficient.

The questions of nullity and absolute periodicity are motivated by
Ivrii's work \cite{Iv} and the study of periodic bicharacteristics by
Safarov and Vassiliev \cite{SV}. Our conclusions concern the collision
dynamics at fixed field and speed. A spectral asymptotic would require
separate hypotheses. Background on magnetic dynamics and its generating
functions is in \cite{RB,BK}. For the corresponding questions about short
orbits with straight flights see \cite{Ry,Vo,Wo,GK}, and for the role of
distinct analytic mirrors see \cite{Gl}. The distinction between large
finite orders and infinite order is important even for the classical
billiard map. Callis \cite[Theorem~1]{Ca} constructs arbitrarily
high orders by perturbing the table, with the period allowed to vary.
Here one can keep the field and the period fixed.

\begin{mainthm}[Open sets of periodic orbits]\label{th:examples}
For every $B>0$ and $k\ge2$ there are bounded connected $C^\infty$ tables
$\Omega_k^{\mathrm{flat}}$ and $\Omega_k^{\mathrm{circ}}$ on which a nonempty
open set in the collision section has primitive period $2k$. The first uses
opposite faces on $k$ parallel lines. The second uses opposite faces on
$k$ concentric circles and has strictly nonzero curvature at every impact
of the family. Both families have action $\pi kR_L$, where action is length minus
$B$ times signed area.
\end{mainthm}

Bialy \cite[Theorem~1.1]{Bi} constructs centrally symmetric convex
tables in a weak magnetic field with a rotational invariant \emph{curve}
of four-periodic states. Such a curve has the dimension allowed by
Theorem~\ref{th:period} below. In Theorem~\ref{th:examples} the periodic
states fill an \emph{open subset of the two-dimensional section}.
The use of opposite faces of the same support will explain why these
examples require nonconvex tables.

We use complex coordinates $(w,\bar w)$ on the center plane and $(W,\bar W)$
on the position plane. A bar on a coordinate denotes the second independent
coordinate after complexification. Put $\tau=\dd W/\dd\bar W$. Lengths in
the next two statements are in units of $R_L$.

\begin{mainthm}[Algebraic rigidity]\label{th:rigid}
Let $M$ be an irreducible complex plane curve defined over the reals with
a smooth real arc, neither coordinate constant. Suppose a nonconstant
$J\in\C[w,\bar w]$ satisfies
\begin{equation}\label{eq:rel}
 J(W+z,\bar W+z^{-1})=\mu z^m J(W-\tau/z,\bar W-z/\tau)
\end{equation}
over $\C(M)$, with $m\in\Z$ and $\mu\in\C(M)^*$. Then $M$ is a line or
a circle. The conclusion also holds for a nonconstant rational
integral on center space, or for a smooth first integral polynomial in
velocity and nonconstant on the interior unit tangent bundle. In the
latter case we assume free-flow invariance throughout that bundle over
a connected open set, continuity up to a reflecting arc of $M$ and the
reflection law there. Lines and circles admit such integrals.
\end{mainthm}

Equation \eqref{eq:rel} expresses invariance of the zero divisor on the
punctured parameter line, with multiplicities. Bialy and Mironov
\cite{BM} obtained algebraicity and restrictions on the offsets in
the weak-field regime. Bialy, Mironov and Shalom
\cite[Theorem~1.1]{BMS} obtained nonsingularity restrictions on the
offsets in the strong-field regime. For polynomial rigidity with
geodesic flights see \cite{GP}. Bhandari \cite[Theorem~1.1]{Bh} proves
disk rigidity for a smooth Jordan boundary when the Larmor radius is
less than half its maximal embedded tubular radius. Qianghao Wu
\cite[Theorem~2(a),(b)]{Wu} treats every nonzero constant field.
For an integral polynomial in velocity, invariant on the entire
unit tangent bundle with coefficients continuous up to the reflecting
arcs, he allows a single $C^1$ arc. Several such arcs must all lie on
parallel lines or all on concentric circles.

Theorem~\ref{th:rigid} allows more general input on the Larmor-center
plane. For an algebraic caustic it suffices to know that its divisor
is invariant, even if the defining polynomial acquires the multiplier
in \eqref{eq:rel}. The criterion also covers rational first integrals
with poles. Once we obtain the real invariant polynomial
$F=JJ^*$, the function $\Phi(P,v)=F(P+J_0v)$, with $J_0$ the positive
quarter turn, satisfies Wu's single-arc hypothesis
(Remark~\ref{rem:wu}). His result then implies the line-or-circle
conclusion. Our self-contained proof uses
Wu's unipotent transformation at equal poles \cite[Lemma~10 and
Proposition~11(ii)]{Wu}. The divisor reduction is essential in
Lemma~\ref{lem:plane}, where transport of square classes initially
controls only the parity of intersection multiplicities.

A formal mirror is a real formal graph with a specified base point and
tangent. A letter acts by choosing a transverse intersection of a moving
unit circle with this graph and reflecting the center in the normal at
that intersection. A word specifies the successive choices at the base
centers. Transversality gives a unique series for each intersection
by implicit solution, and each step is locally invertible by reflection
at the same mark. On a line or a circle the two choices give inverse maps. We may
interchange two distinct neighboring supports if they are parallel
lines or concentric circles, retaining the signs of the choices. We may delete consecutive
inverse choices on the same support, and we may delete two consecutive
reflections at the very same marked germ and point. The meaning of these
operations on series is detailed in Section~\ref{sec:fields}.

\begin{mainthm}[Formal paths]\label{th:words}
For any finite transverse word of real formal mirrors the center map is
the identity as a formal series if and only if the word reduces to the
empty word by these operations.
\end{mainthm}

\begin{mainthm}[Periodic sets and order]\label{th:period}
Fix $B>0$ and $q\ge1$.
\begin{enumerate}
\item At a flat regular return on a smooth or piecewise smooth table,
$q$ is even and at least four. At each hit the boundary has the full
Taylor series of a line or a circle. Each such support is hit equally
often from its two sides. More precisely the signed word must reduce
as in Theorem~\ref{th:words}. On an open set of identical returns the
supports are actual segments and arcs.
\item Every regular return has finite order on a convex smooth or
piecewise smooth table, on any table with analytic boundary, and on
any smooth or piecewise smooth table when $q$ is odd or $q=2$.
The periodic states in these cases are covered by countably many smooth
curves and have Liouville measure zero. The Hausdorff dimension bounds
are one on the section and two in the colliding flow. For each $q\ge2$,
both bounds are attained in every disk of radius less than $R_L$. For $q=1$ the regular return set is
empty in every table.
\item For convex tables, and for arbitrary tables when $q$ is odd or
$q=2$, the order is at most a computable $\Nm(q)$ independent of the
table and field. Local $C^{\Nm(q)+1}$ regularity suffices for this
conclusion and nullity. The measure of $\epsilon$-near returns on compact
subsets of the regular domain is $O(\epsilon^{1/\Nm(q)})$.
\item At each even $q\ge4$ there are smooth flat returns with no line
or circle arc through a specified hit, and analytic tables with finite
orders arbitrarily large. In the analytic case a bound and the associated
sublevel estimate still hold on each fixed compact regular set, with an
exponent allowed to depend on the table and the set.
\end{enumerate}
\end{mainthm}

What can a high but finite return order tell us about the wall?
At each hit take the osculating circle, using the tangent line at zero
curvature. Give it the side of the actual solid, that is, the side
exterior to the table. These oriented supports form the \emph{osculating
word}. It uses exactly the original positions, tangents and centers.
At hit $i$ write $\rho_i$ for the first degree at which the boundary graph
differs from its osculating support in common tangent coordinates,
and put $\rho=\min_i\rho_i$. Thus $\rho\ge3$, with $\infty$ allowed.
Write $\ell$ for the return order, including $\infty$ at a flat return.

\newpage
\begin{mainthm}[Order and osculation]\label{th:contact}
For each $q$ there are computable integers $N=\Nm(q)\ge3$ and
$L=L(q)\ge1$ with the following properties at any regular $q$-return.
\begin{enumerate}
\item If the osculating word does not reduce to the empty word, then
$\ell\le N$. This assertion only needs $C^{N+1}$ boundary pieces.
\item If the word reduces, then $q$ is even, $q\ge4$, and on smooth pieces
\begin{equation}\label{eq:orders}
                 \rho-1\ \le\ \ell\ \le\ N+L(\rho-3).
\end{equation}
In particular $\ell=\infty$ exactly when $\rho=\infty$ in this case.
\end{enumerate}
\end{mainthm}

Thus, at fixed period, unbounded orders force arbitrarily high contact
at \emph{every} hit. Reduction alone restricts the length.

\begin{mainthm}[Length and action]\label{th:spectrum}
At any regular $q$-return with reducible osculating word, in particular
whenever $\ell>\Nm(q)$, the length and magnetic action satisfy
\begin{equation}\label{eq:spectrum}
  \operatorname{length}=2\pi mR_L,\qquad \oa=\pi m R_L,\qquad
                 m\in\{2,\ldots,q-2\}.
\end{equation}
For every even $q\ge4$ and every $B>0$, each value occurs on an open
set of primitive $q$-returns, both with parallel segments and with
concentric arcs. Each value also occurs at primitive returns of every
prescribed finite order $\ell\ge2$ on analytic tables.
\end{mainthm}

On a simply connected table a winding number argument excludes
single-pencil returns of this kind and gives the uniform order bound
for $q<12$ (Corollary~\ref{cor:simple}).

Positive measure need not come from an open set. For a line or circle
$S$ put $E(S)=\{p:\text{the osculating support at }p\text{ is }S\}$
on the regular boundary, forgetting the side. Density means arclength
density in the boundary.

\begin{mainthm}[Positive measure]\label{th:density}
On a smooth or piecewise smooth table the regular $q$-return set has
positive measure if and only if it contains a state with reducible
osculating word for which each impact $P_i$ is a density point of
$E(S_i)$ for its own support $S_i$. Almost every $q$-return has these
properties. The same statements hold for least period $q$.
For every even $q\ge4$ and $B>0$ there is a smooth table with a
positive-measure set of primitive $q$-returns but no open set of
$q$-returns.
\end{mainthm}

\paragraph{Plan of proof.}
Cut an itinerary at a center. How much do the marks on one side
determine on the other? For algebraic impacts we track the sign of
the permutation of the conjugate choices. A nonalgebraic impact
introduces a free parameter unless the two ends determine each other.
To exclude that dependence we switch the first intervening choice
and compare the resulting germs near grazing. A single induction
combines the two arguments. Closure would fix a nontrivial shift or
rotation, or leave at most two choices for a mark that must have more.

The descent of square classes through towers of fields, the switch of
two nearby contacts and the joint induction on path length are shared
with our work on smooth Euclidean billiards \cite{PWE}. Related versions
appear in the complex planar identity problem \cite{PWC} and in outer
billiards \cite{PWO}, where real specialization also gives a uniform
order bound. Here the magnetic action can change sign, so positivity
of length cannot rule out a physical identity. We compute the constants
of the magnetic incidence derivation, use divisor rigidity to transport
plane classes, and prove a four-sheet sign test that includes circular
cubics and bicircular quartics. Theorem~\ref{th:words} identifies the
commuting pencils of parallel lines and concentric circles. Their
opposite faces make the open periodic sets of Theorem~\ref{th:examples}
possible. Sections~\ref{sec:sharp} and \ref{sec:uniform} pass from
formal identities to actual returns. The key to a uniform order test is
that reducibility of the osculating word is a closed condition on
regular jets, even as a circle flattens to a line.
Sections~\ref{sec:spectrum} and \ref{sec:density} use the same deletion
of balanced blocks twice, first to count whole turns and then to
separate the two impact parameters of a cancelling pair.

\section{The center map and its action}\label{sec:kin}

Write $J_0(x,y)=(-y,x)$ and $X\times Y=\det(X,Y)$. We scale space and
time by $B$, so speed remains one. Along a free arc $\ddot X=J_0\dot X$,
\[
 C=X+J_0\dot X,\qquad \dot X=J_0(X-C).
\]
The center determines the orientation. If $P$ is a hit and $t$ a unit
tangent, the specular law gives
\begin{equation}\label{eq:mirror}
 C'=C-2((C-P)\cdot t)t,\qquad
 (w',\bar w')=(W-\tau/z,\bar W-z/\tau),\quad z=w-W.
\end{equation}
Indeed the reflection of velocity in the tangent becomes reflection of
$C-P$ in the normal after the quarter turn. The scalar product on complex
vectors below is bilinear. For an unnormalized tangent one divides the
subtracted term by $t\cdot t$.

Let $P(s)$ be parametrized by arclength, $n=J_0t$, $t'=\kappa n$,
and $C=P+c t+h n$ with $c=\cos\phi$, $h=\sin\phi$. Transversality means
$c\ne0$. The columns of the differential with respect to $s,\phi$ in
this frame are $(1-\kappa h,\kappa c)^t$ and $(-h,c)^t$.
For $C'=P-c t+h n$ they are $(1-\kappa h,-\kappa c)^t$ and $(h,c)^t$.
Consequently center coordinates are local coordinates on the incoming
section, and, with $D=\dd C'/\dd C$,
\begin{equation}\label{eq:D}
 D=\begin{pmatrix}1-2\kappa h&2h(1-\kappa h)/c\\
                   -2\kappa c&1-2\kappa h\end{pmatrix},
 \quad \det D=1,\quad
 (D^tD-I)_{12}=\frac{2(\kappa-h)(2\kappa h-1)}c .
\end{equation}
In particular $\dd u\,\dd v$ for $C=(u,v)$ is the unsigned collision
measure $|c|\,\dd s\,\dd\phi$ in this chart. The change from incoming to
outgoing incidence has the same Jacobian in absolute value.
In physical coordinates the center area element is
$R_L|c|\,\dd s_{\rm phys}\,\dd\phi$. We use this relation chart by
chart. Different incoming states can have the same center.

\begin{prop}\label{prop:action}
Hold the magnetic field $B$, the unit speed and the reflecting curve
germs fixed along the family.
The action $\oa=\sum_i\ell_i-B\,\mathrm{SignedArea}$ is constant on
each connected differentiable family of closed reflected paths and on
each formal family with fixed local choices of flight angles. All three
signs occur for physical colliding periodic paths.
\end{prop}
\begin{proof}
Use algebraic area $\frac12\int X\times\dd X$, including multiplicities.
In scaled coordinates the action of an arc $P Q$ of angle $\theta$ is
\begin{equation}\label{eq:action}
 \theta-\tfrac12\{\theta+C\times(Q-P)\}
 =\tfrac12\{\theta-C\times(Q-P)\}.
\end{equation}
This follows by putting $X=C+(\cos t,\sin t)$. In the variation of
$\int (|\dot X|-J_0X\cdot\dot X/2)\,\dd t$, integration by parts gives
interior coefficient $-\ddot X+J_0\dot X$ at unit speed. The endpoint
terms are $(\dot X-J_0X/2)\cdot\delta X$ with opposite signs at the two
ends. Summing leaves the velocity jump paired with a tangent displacement,
hence zero. Differentiating the same identities in the formal parameters
proves constancy there. Rescaling multiplies \eqref{eq:action} by $R_L$.

For the sign assertion we vary the table. Take the inner circle of the annulus
$r<|X|<6$, $1<r\le2$, and consecutive vertices of a counterclockwise
regular decagon on it. Write $\beta=\pi/10$, $b=r\sin\beta$ and
$d=r\cos\beta-\sqrt{1-b^2}>0$. In axes bisecting the side, the vertices
are $(r\cos\beta,\pm b)$ and the center is $(d,0)$. On the short arc
$|X|^2=1+d^2+2d\cos t$ is strictly greater than $r^2$ between the
endpoints and $|X|<6$. The radial velocities are opposite and nonzero,
and the tangential components agree at each join by rotation. The total
action is
\[
 10\big(\arcsin b-db\big).
\]
It tends to $\pi$ as $r\downarrow1$. At $r=2$ we have
$.618<b<.619$, $\cos\beta>.951$, $\sqrt{1-b^2}<.787$ and
$\arcsin b<.67$ (use $\sin\beta=(\sqrt5-1)/4$ and
$\sin(.67)\ge .67-.67^3/6$). Thus $db>.67$.
Continuity gives a zero strictly inside the parameter interval.
\end{proof}

For straight flights the perimeter of a nontrivial closed path is
positive. The magnetic action has no analogous sign constraint.
Even strict positivity of a constant action is compatible with an
open set of returns, as the next construction shows. This is why we
will examine the two ends of a word directly.

\section{Two families for every even period at least four}\label{sec:examples}

At a horizontal line $Y=y$ the two impacts of $C=(u,v)$ are
$(u\pm a,y)$, where $a=\sqrt{1-(v-y)^2}$. The vertical velocities are
$\pm a$ and the maps are $(u,v)\mapsto(u\pm2a,v)$.
At $|P|=R$, writing $C=d e^{\im\theta}$ and
\[
 \alpha(d;R)=\arccos\frac{d^2+R^2-1}{2dR},\qquad |R-1|<d<R+1,
\]
the impacts have arguments $\theta\pm\alpha$, radial velocities
$\mp d\sin\alpha$, and outgoing center arguments $\theta\pm2\alpha$.
These formulas follow from \eqref{eq:mirror} and the cosine rule.
Thus an approach from inside uses the minus sign. Each set of maps with
a common axis or a common center commutes.

\subsection{The reference itineraries}
For the parallel family choose
\[
 a_j=\tfrac45+\tfrac1{10}5^{-j},\qquad y_j=\sqrt{1-a_j^2},
 \qquad 1\le j\le k,\qquad C_0=(0,0).
\]
Visit levels $1,\ldots,k$ from below and then levels $1,\ldots,k$ from
above in that same order. For the concentric family take
\[
 d_0=\tfrac32,\qquad b_j=\frac{1/2+5^{-j}/10}{k},\qquad
 R_j=d_0\cos b_j+\sqrt{1-d_0^2\sin^2 b_j},\qquad C_0=(d_0,0).
\]
Here $0<b_j\le .26$, so the square root is positive,
$\alpha(d_0;R_j)=b_j$, and the radii are distinct by strict decrease of
the displayed function of $b_j$ on this interval. Visit $1,\ldots,k$ from inside, then
$1,\ldots,k$ from outside. All impacts are transverse. For all nearby
initial centers the two lists of shifts cancel identically, since $v$
or $d$ is unchanged throughout.

\subsection{Separation and first return}
Use $x=u$ in the first construction and $x=-\theta$ in the second. Put
$p_j=a_j$ or $b_j$, respectively. The reference center coordinates
at cuts $0,\ldots,2k-1$ are
\[
 x_S=2\sum_{j\in S}p_j,\qquad
 S=\varnothing,\ \{1\},\ldots,\{1,\ldots,k\},\
 \{2,\ldots,k\},\ldots,\{k\}.
\]
For the angular calculation $2\sum b_j<1.05$, so even the candidate
arguments $x_S\pm b_j$ lie in one interval of length less than $2\pi$.
There is no congruence ambiguity.

If $d_j\in\Z$, $|d_j|\le2$ and $\sum d_jp_j=0$, multiply by $10$
or $10k$. The constant part is $8\sum d_j$ or $5\sum d_j$ and
$|\sum d_j5^{-j}|\le1/2$. Both sums vanish separately. A first nonzero
digit at $r$ cannot be canceled since $2\sum_{j>r}5^{-j}=5^{-r}/2$.
Thus all digits vanish. In particular all the indicated sets give distinct
centers. At level $m$ the two prescribed coordinates are $x_H+p_m$
for $H=\{1,\ldots,m-1\}$ and $H=\{m+1,\ldots,k\}$. They differ because
$k\ge2$. Any other incidence would give $x_S+\sigma p_m=x_H+p_m$,
$\sigma=\pm1$. Applying the digit test to
\[
 d_j=\mathbf1_S(j)-\mathbf1_H(j)-\tfrac{1-\sigma}{2}\mathbf1_{\{m\}}(j)
\]
gives exactly $S=H$ or $S=H\cup\{m\}$, the two incident circles. This
proves separation from every nonincident full flight circle. Every
intermediate center differs from the initial center, a strict property
that persists on a neighborhood. Hence the period is primitive.

\subsection{Smooth realization}
Choose disjoint small disks about the $2k$ impacts missing all nonincident
circles. In each disk take smooth coordinates $(s,h)$ along the intended
support and in its normal direction, with $h>0$ on the solid side.
The incoming and outgoing arcs, restricted to sufficiently short one-sided
intervals, have $h<0$ except at the endpoint, by strict transversality.
The rest of those compact arcs misses the impact since each arc has angle
strictly between zero and $2\pi$. Shrink the disks to miss those remainders.

For an explicit island start with $s^2+(h-\rho)^2\le\rho^2$ in this
chart. On $|s|<\rho$ replace the lower graph by
\[
 \chi(s)\big(\rho-\sqrt{\rho^2-s^2}\big),\qquad
 \chi(s)=\frac{b(s^2-\rho^2/16)}
 {b(s^2-\rho^2/16)+b(\rho^2/4-s^2)},
 \quad b(t)=\begin{cases}e^{-1/t}&t>0,\\0&t\le0.\end{cases}
\]
The graph agrees with the old one near both ends, is zero for
$|s|\le\rho/4$, and is nonnegative. For small $\rho$ this gives a
smooth embedded closed disk $K_i$ within the chosen neighborhood.
Remove the islands from $D_{R_{\rm out}}$ with, for example,
$R_{\rm out}=4k+10$. The complement is connected, since paths can
detour around the disjoint disks in disjoint exterior collars. Shrinking
the initial open set keeps the hits in the central faces, preserves
the strict derivative signs near them and preserves all compact
clearances. The arcs therefore have the claimed \emph{first} hits.
The circular faces have curvature of magnitude $1/R_j$.
Equation \eqref{eq:D} gives positive section measure. Dilating the entire
construction by $R_L$ proves the dynamical assertions of
Theorem~\ref{th:examples}.

\subsection{Action of the reference itineraries}
Write $\beta_j=\arcsin(y_j-v)$ near the reference center. These angles
increase strictly with $j$. At a positive hit the incoming and outgoing
radius arguments are $\beta_j,\pi-\beta_j$, and at a negative hit they
are reversed. The successive angles within the two lists are
$\pi+\beta_j+\beta_{j+1}$ and $\pi-\beta_j-\beta_{j+1}$ for $j<k$.
The two joins contribute $\beta_k-\beta_1$ and $2\pi+\beta_1-\beta_k$.
Thus the length in scaled units is $2\pi k$. With $C_i$ the center
after hit $i$, cyclic summation gives
\[
 \sum_i C_i\times(P_{i+1}-P_i)
 =\sum_i(C_{i-1}-C_i)\times P_i=0,
\]
because the two opposite horizontal shifts at each height have the
same magnitude. Formula \eqref{eq:action} gives $\oa=\pi kR_L$.

The circular reference orbit has the same action. Put
$\gamma_j=b_j+\arcsin(d_0\sin b_j)$. These angles decrease strictly
and lie in $(0,\pi/2)$. Indeed $b_j\le .26$ and $d_0\sin b_j<1/2$.
Write $\sigma=1$ for the inside list and $\sigma=-1$ for the outside
list. Relative to the argument of the corresponding center, the
incoming and outgoing radius arguments at a hit are $-\sigma\gamma_j$
and $\sigma\gamma_j$. This follows by resolving the unit radius along
the radial and tangential directions at the hit, where its radial
component is $R_j-d_0\cos b_j>0$. The successive flight angles within
the lists are $2\pi-\gamma_j-\gamma_{j+1}$ and
$\gamma_j+\gamma_{j+1}$. The joins have angles
$\gamma_1-\gamma_k$ and $2\pi+\gamma_k-\gamma_1$. The sum is again
$2\pi k$, and the two terms
$(C_{i-1}-C_i)\times P_i=-2\sigma d_0R_j\sin b_j$ at each radius
cancel. This also gives the action on a connected neighborhood of
the reference state by Proposition~\ref{prop:action}.

\section{A single invariant divisor}\label{sec:divisor}

We give the proof of Theorem~\ref{th:rigid}. In this section write
$X=W$, $Y=\bar W$, and use $x,y$ as independent polynomial variables
in the same complex coordinates. Neither coordinate on $M$ is constant.

\subsection{Reduction to an invariant real polynomial}
If $M$ is a circle the necessity is settled, so assume otherwise.
For a rational first integral $A/B_0$ in lowest terms, the common finite
zero set of $A,B_0$ misses the generic unit circle about a point of $M$.
Indeed a fixed base point on every such circle would put $M$ on a unit
circle. Thus the restrictions are coprime Laurent polynomials over
$\C(M)$, even after algebraic closure. Reflection is an automorphism of
this Laurent ring. Cross multiplication and unique factorization show
that the two restrictions and their reflected pair differ by a common
unit $\mu z^m$. At least one polynomial is nonconstant. This also explains
the unit in \eqref{eq:rel}.

For clarity, the passage from the velocity formulation is local. On an
interior flow box the integral has the form $G(C)$, since varying time
at fixed center fills the remaining coordinate. For fixed position $P$,
its restriction to $C=P+(\cos\theta,\sin\theta)$ is a trigonometric
polynomial of degree at most the velocity degree $l$. Hence
\[
 \partial_\theta\prod_{j=1}^l(\partial_\theta^2+j^2)G(C)=0.
\]
At fixed $C$ the radius direction varies in an open interval. In this
identity of trigonometric polynomials the modes $\pm(2l+1)$ come only
from putting all derivatives on $G$, since each differentiated radius
factor contributes at most one mode. Their coefficients are nonzero
constant multiples of $\partial_w^{2l+1}G$ and
$\partial_{\bar w}^{2l+1}G$. Both vanish. All derivatives of total order
$4l+1$ therefore vanish, and Taylor's formula gives a polynomial.
Overlapping boxes give the same polynomial on an open set of centers.
Connectedness of the interior unit phase space propagates it globally.
At a reflecting arc the identity on an open interval of directions
extends in $z$ and then along an irreducible algebraic mirror.

Let $J^*(x,y)$ be obtained by conjugating the coefficients and interchanging
the variables. On the real locus $|z|=1$ and $\bar\tau=\tau^{-1}$.
Multiplying \eqref{eq:rel} by its conjugate yields for $F=JJ^*$ an
identity with multiplier $|\mu|^2$ and no power of $z$. Applying the
involution twice makes the multiplier square to one, hence it is one.
Here a nonzero polynomial cannot vanish on infinitely many distinct
circles. The identities extend from real points by polynomial division
or irreducibility. Write $d=\deg_x F=\deg_y F>0$ and let $A(y)$ and
$B_1(x)$ be the respective leading coefficients. Comparison at $z^d$
gives
\begin{equation}\label{eq:inv}
 F(X+z,Y+1/z)=F(X-\tau/z,Y-z/\tau),\qquad
 (-\tau)^d=B_1(X)/A(Y).
\end{equation}

\begin{remark}[Reduction to Wu's single-arc theorem]\label{rem:wu}
Take a small smooth real subarc of $M$ where \eqref{eq:inv} is regular
and a connected open set on one side having that subarc in its boundary.
Specify just this arc for reflection. In scaled coordinates
$\Phi(P,v)=F(P+J_0v)$ is real and polynomial in $v$ with continuous
coefficients up to the arc. Its argument is constant in free motion,
and \eqref{eq:inv} gives reflection invariance for every unit $v$.
Even with $v$ fixed the centers fill an open set, so $\Phi$ is
nonconstant on the unit tangent bundle. Thus \cite[Theorem~2(a)]{Wu}
places the arc on a line or circle, which equals $M$ by irreducibility.
This implication applies also to a rational integral after the
Laurent-unit reduction above. We give the pole argument to keep the
divisor criterion used for square classes self-contained.
\end{remark}

\paragraph{Branch conventions.}
We use orders on the smooth branches of an algebraic curve. Here is
one construction of the facts about branches used below. Project onto
a nonconstant coordinate, completing the base to a sphere. Away from
the finitely many zeros and poles of the discriminant and leading
coefficient the other coordinate is given by distinct holomorphic roots.
Around a deleted point, continuation permutes the roots. On each cycle of
length $r$, substituting the $r$th power of a local parameter makes a
root single-valued. The elementary monic root bound
$1+\max|a_j|$ for coefficients $a_j$ gives at most a pole. Filling in
these punctures gives the compact surface of branches. It is connected,
since a separate orbit of roots would give a factor with single-valued
meromorphic coefficients on the sphere, hence rational coefficients.
On this surface a nonconstant function has equally many zeros and poles
with orders counted. For example its number of inverse images is constant
away from critical values and a local term $ct^r$ counts $r$ inverse
images on nearby fibers. These arguments apply also after changing the
projection. We use in particular that a function with zero differential
is constant.

\subsection{Two poles of equal order}
At a branch where $X\sim\alpha t^{-p}$ and $Y\sim\beta t^{-p}$, put
$z=\alpha h t^{-p}$ in \eqref{eq:inv}. With $N=\deg F$ and
$G(U,V)=F_N(\alpha U,\beta V)$ for the highest homogeneous part, the
leading identity is
\[
 G(1+h,1)=G(1,1-h).
\]
It holds first for generic $h$ and hence identically. Homogenizing gives
$G(U,V)=G(V,2V-U)$, the unipotent substitution of
\cite[Lemma~10 and Proposition~11(ii)]{Wu}. The root divisor in the
coordinate $\lambda=U/V$, including any root at infinity, is invariant
under the inverse projective transformation $T(\lambda)=2-1/\lambda$.
Since $T(1+1/s)=1+1/(s+1)$, only $1$ has a finite orbit.
It follows that $F_N=c(\beta x-\alpha y)^N$. Thus $d=N$ and both
leading coefficients in \eqref{eq:inv} are constant. This forces $\tau$
to be constant and $M$ to be a line.

\subsection{Two poles of different orders}
By conjugation suppose $X\sim\alpha t^{-p}$, $Y\sim\beta t^{-r}$,
$0<p<r$. Then $\tau\sim p\alpha t^{r-p}/(r\beta)$. Take the terms of
$F$ of maximum weight $pi+rj$ on $x^iy^j$, and replace $x,y$ by
$\alpha U,\beta V$ in this sum to obtain $G$. Writing $p',r'$ for $p,r$
divided by their greatest common divisor, we have
\[
 G=cU^iV^j\prod_{\nu=1}^s(U^{r'}-\lambda_\nu V^{p'}),\qquad
 G(1+h,1)=G(1,1-r'h/p').
\]
Indeed consecutive possible exponents differ by $(r',-p')$, so the
factorization follows from one-variable factorization after removing
the two minimal powers. All $\lambda_\nu\ne0$. The identity follows
with the same substitution for $z$ as above. Neither evaluation is
identically zero.

For later use consider simultaneously the variant
\begin{equation}\label{eq:weights}
 G=cU^iV^j\prod_{\nu=1}^s(U^{r'}V^{p'}-\lambda_\nu),\qquad
 G(1+h,1)=G(1,1+r'h/p').
\end{equation}
In both situations the common degree is $D=i+sr'=j+sp'>0$.
For $s=0$ the two root locations differ. For $p'\ge2$ the sums of roots
are $-D$ and $\pm Dp'/r'$, since the constants in the binomials cannot
affect the next-to-leading coefficient. This is impossible. For $p'=1$
and $s>0$ the zero at $h=\pm1/r'$ on the right has order
$j=i+s(r'-1)$, and on the left it has order at most $s$.
Thus $r'=2$, $i=0$, $j=s$. In the first identity all $\lambda_\nu=9/4$,
so the additional left root $-5/2$ is neither $1/2$ nor $5/18$.
In \eqref{eq:weights} all $\lambda_\nu=1/4$ and the additional left root
$-3/2$ is neither $-1/2$ nor $-3/8$. Both possibilities are excluded.

\subsection{One pole}
There remains a branch with
\[
 X=X_0+\alpha t^a+\cdots,\qquad Y\sim\beta t^{-r},\qquad
 \tau\sim-\frac{a\alpha}{r\beta}t^{a+r},\qquad a,r>0 .
\]
Such a branch exists if the previous cases do not apply, since $Y$
has a pole. Expand $F-F(X_0,0)=\sum c_{ij}(x-X_0)^iy^j$, putting
$z=u t^a$. For $a<r$ use the minimum weight $ai-rj$. On the two sides
the leading pairs, after removal of $t^a,t^{-r}$, are
$(\alpha+u,\beta)$ and $(\alpha,\beta(1+ru/(a\alpha)))$.
The terms of this weight differ in exponent by multiples of
$(r',a')$, giving exactly \eqref{eq:weights} with $h=u/\alpha$ and
$p'=a'$. The removed constant ensures the slice is nonconstant.

Set $L=\min(i-j)$ and $P_L(S)=\sum_{i-j=L}c_{ij}S^j$.
For $a>r$ the leading pairs and their scales are
\[
 ((\alpha+u)t^a,u^{-1}t^{-a}),\qquad
 ((a\alpha/(r\beta u))t^r,\beta(1+ru/(a\alpha))t^{-r}).
\]
The coefficients at orders $aL,rL$ are the first factors without the
powers of $t$, raised to $L$, times $P_L$ of the corresponding scaled
product. These products are $1+\alpha/u$ and $1+a\alpha/(ru)$, both
nonconstant. The orders must be equal, so $L=0$. Invariance of $P_0$
under dilation about $1$ by $a/r>1$ forces it to be constant, impossible
since $c_{00}$ was removed.

For $a=r$ the two scaled products are the same,
$S=(\alpha+u)(\beta+1/u)$. The leading identity reduces to
\[
 (\alpha+u)^L P_L(S)
 =\big((\alpha/\beta)(\beta+1/u)\big)^L P_L(S).
\]
The ratio of the two bases is nonconstant and $P_L(S)\ne0$,
so $L=0$. Thus $i\ge j$ throughout. In particular $(x-X_0)^d$
divides $B_1(x)$, of degree at most $d$. By reality $A(y)$ is the
conjugate polynomial. Equation \eqref{eq:inv} gives
\[
 \tau=\zeta\,\frac{X-X_0}{Y-\overline{X_0}}
\]
for a constant $\zeta$. The ratio of the logarithmic differentials
at this branch has limit $-1$, so $\zeta=-1$. The product
$(X-X_0)(Y-\overline{X_0})$ is constant, positive on the real arc.
This proves necessity. A line preserves the normal coordinate of the
center, and a circle preserves its squared distance from the circle
center. Both are polynomial in velocity. This proves
Theorem~\ref{th:rigid}.

\begin{remark}\label{rem:offset}
A nonalgebraic formal graph cannot preserve a nonconstant polynomial
either. At either fixed direction $z^2=-\tau$ of \eqref{eq:mirror},
differentiate the invariant polynomial on the unit circle. Its derivative
in the tangent direction is zero because the involution has derivative
$-1$ there. The two offsets $P\pm n$ have this tangent, so the polynomial
is constant along each. A nonconstant algebraic offset would make $P$
algebraic, since a unit normal to an algebraic curve is algebraic over
its point and gives $P$ by a translation of length one. A constant
offset gives a circle. The same argument shows that both offsets of
a nonalgebraic graph have algebraically independent coordinates, and
that neither is stationary at a generic point.
\end{remark}

\section{Formal incidences}\label{sec:fields}

We now work towards Theorem~\ref{th:words}. We use a generic point of
a formal graph to mean its two coordinate series in the fraction field
of its parameter ring. A property asserted there need not hold at the
constant term. In particular a curvature which is not identically one
may equal one at the base point.

\subsection{Marks, inverses and reductions}
Work in a fraction field of formal series in two independent center
increments. A mark on the graph $P=(x,f(x))$ consists of $P$ and
all the individual jets $f^{(j)}(x)$, with the origin translated as
needed. Its individual field is
$\jfield=\C(x,f(x),f'(x),\ldots)$, with derivative in $x$. Its constants
are $\C$ by Laurent expansion. A change to another regular graph
projection is rational on jets by repeated implicit differentiation.
A label records the polynomial relations of these marked coordinates,
with the projections identified in this way. In particular an algebraic
label is the irreducible curve containing the germ. At the generic
point of such a curve all jets are rational in its position by implicit
differentiation. Otherwise the position has transcendence degree two.

An algebraic label always has a smooth real arc, even if the base point
of the graph is singular on its curve. Indeed, in real Cartesian
coordinates let $p$ be an irreducible complex equation of the graph.
Its coefficientwise conjugate vanishes on the same nonconstant formal
point, so the two equations are associates, since distinct irreducible
plane curves meet in only finitely many points. Normalize one coefficient
to one to make $p$ real. The generic point avoids the finite singular
locus. Thus $p=0$ and $p_x^2+p_y^2>0$ hold in the ordered real Laurent
field of the graph parameter. Passing to its real closure and applying
real closed field elimination with the coefficients of $p$ held fixed
gives a solution in $\R^2$ (see Lemma~\ref{lem:signs}). The real implicit
function theorem gives the arc. In particular neither complex coordinate
is constant, as required in Theorem~\ref{th:rigid}.

At a cut write $K_C=\C(u,v)$ for its center field, denoted simply $K$
when the cut is clear. The incidence field $H$ of one mark is
$\jfield(z)$, with $z=w-W$ a free variable. Indeed the graph coordinate
and the circle parameter are independent local coordinates by
\eqref{eq:D}. The reflected incidence has the same field, since
$z\mapsto-\tau/z$ is an involution. For a path $U$, let $E_U$ be generated
by its centers and marks, with the empty path giving just the cut field.
For $P=(x,f(x))$ the incidence equation gives
\[
 \partial_u x=(x-u)/D_0,\quad \partial_v x=(f(x)-v)/D_0,\qquad
 D_0=(P-C)\cdot(1,f'(x))\ne0 .
\]
The individual jets differentiate by the chain rule. Each path field is
therefore stable under the two commuting coordinate derivatives of any
of its centers, since changes of coordinates have invertible Jacobians
over that field. Their common constants are $\C$, as is seen by iterated
Laurent expansion. The same holds in algebraic extensions by differentiating
the monic minimal polynomial of a constant.

Use the formulas of Section~\ref{sec:examples} to combine consecutive
choices on one line or circle into powers $T^n$, deleting zero powers.
Each distinct support in a block of parallel lines or concentric circles
may be brought to the front of that block. Its choice is transported by
the unchanged $v$ or $d$ and the new horizontal coordinate or angle.
The operation uses the complete supporting line or circle. No assumption about other physical boundary points is
involved. The fields agree across an interchange because the individual shifts, or the ratios of successive complex center
coordinates relative to the common origin, recover the choices and can
be used in either order. For a nonzero power the two conjugate shifts or
multipliers are distinct rational functions on the quadratic cover, so
the outside centers still generate its whole field. We count the power
as one letter.

For other mirrors two consecutive equal positions at the shared cut
give identical marked germs. Indeed the position is submersive onto a
graph coordinate, so equality of graph values after this substitution
implies equality of graph series. Such a pair cancels by
\eqref{eq:mirror}. We call a word \emph{reduced} when these deletions
and combinations are exhausted, allowing all the indicated block
reorderings. Distinct consecutive marks on the same algebraic curve of
higher degree remain separate letters. All intervals of a reduced word
are reduced, also when read backwards using the inverse choices.
Reduction terminates since any combination decreases the length.
No uniqueness of the final ordering is needed.

\subsection{A rational first-integral computation}

\begin{lemma}\label{lem:constants}
Let $L\supset\C(w,\bar w)$ carry the two commuting coordinate
derivatives with common constants $\C$. In this lemma put $z=W-w$,
the opposite displacement to \eqref{eq:mirror}, and take it to be an
indeterminate. Then
\[
 \ker_{L(z)}\big(z\partial_w-z^{-1}\partial_{\bar w}-z\partial_z\big)
       =\C(w+z,\bar w+z^{-1}).
\]
\end{lemma}
\begin{proof}
Denote the derivation by $\mathcal D$. For $R$ in its kernel the notation
$R(w+A,\bar w+D;z+U)$ means Taylor translation on the coefficient field
and ordinary substitution in $z$. The formal flow of $\mathcal D$ changes
the triple to
$(w+z(1-\lambda),\bar w+z^{-1}(1-\lambda^{-1}),\lambda z)$,
$\lambda=\exp(-t)$. It fixes $R$. Equating two triples of the same
invariants with last entries $z+U,z+U-c$ gives
\begin{align}
 R(w,\bar w+V;z+U)
 &=R\left(w+c,\bar w-\frac{c}{z(z-c)};z+U-c\right),\label{eq:shift}\\
 V&=\frac{c}{(z+U)(z+U-c)}-\frac{c}{z(z-c)}.\notag
\end{align}
This use of the flow is a formal substitution at $\lambda=1$.

Since $U$ divides $V$, the left series in $U$ has coefficients in
$L(z,c)$. The right side is rational in $U$ of bounded degree over
$L(z)((c))$. To see that the series is rational over $L(z,c)$,
solve for a denominator of this degree with constant term one by
requiring all sufficiently high coefficients of the product to vanish.
The linear equations have a finite row basis and consistency descends
by row reduction. As $V$ depends nontrivially on $c$ over $L(z,U)$,
$c$ is algebraic over $L(z,U,V)$. Substitution of $V$ for an independent
increment is injective on the series ring, for its first term in $c$
has nonzero coefficient over $L(z)((U))$. Thus
$R(w,\bar w+D;z+U)$ is algebraic over $L(z,D,U)$.
The flow replaces a general triple with increments $A,D,U$ by one
with increments $0,D+1/(z+U)-1/(z+U+A),U+A$. The fully translated
series is algebraic as well.

Use independent target variables $\tilde w,\tilde v,\tilde z$ in place
of $w+A,\bar w+D,z+U$. With these targets held fixed the source
derivatives, including $\partial_z$, kill the translated series by
Taylor's formula. The coefficients of its monic minimal polynomial
over $L(z)(\tilde w,\tilde v,\tilde z)$ are therefore constants for
these derivatives, i.e. rational in the targets over $\C$.
Indeed a reduced fraction in independent fixed variables with one
denominator coefficient normalized to one has constant coefficients
if its derivative vanishes. Clear denominators and set the increments
to zero. No nonzero target polynomial vanishes identically there.
It follows that $R$ is algebraic over $\C(w,\bar w,z)$.
In coordinates $X=w+z,Y=\bar w+1/z,z$ the derivation restricts to
$-z\partial_z$. The minimal-polynomial argument now gives algebraicity
over $\C(X,Y)$.

We detail why this last algebraic extension is trivial. A finite
extension of $\C(X,Y)$ which is unramified at all affine curve primes
is trivial. To see this, first use $X$ as variable over
$\overline{\C(Y)}$. A finite branch value is algebraic over $\C(Y)$,
so gives a prime after clearing denominators. Extending constants
does not create ramification there, since locally a parameter remains a
parameter after a separable extension of residue constants. A connected
cover of the line without finite branch values has degree one. Over
the complex numbers this follows by continuing each root over the
simply connected plane, using the branch construction above and the
polynomial growth bound at infinity. For any algebraically closed
constant field of characteristic zero the same argument applies by
taking an algebraic closure of a finitely generated field of definition
inside $\C$. Factorizations and local ramification indices are unchanged
on further algebraically closed extension, since factorization of prescribed
degrees is a finite coefficient system, and branch expansions at any
exceptional value are obtained over the smaller algebraic closure.
Thus the extension is contained in $\overline{\C(Y)}(X)$. A finite
subextension there is a constant extension by finite Galois descent
(the automorphisms act coefficientwise). Applying the line argument
to $Y$ proves the assertion.

Now $X,Y,z$ are independent, so adjoining $z$ to $\C(X,Y,R)$ preserves
its degree and every ramification index at an affine prime. A branch
curve would meet the generic circle
$(X-w)(Y-\bar w)=1$ at finite simple points. Indeed for its irreducible
equation $p$, the extreme powers of $p(w+z,\bar w+1/z)$ are
$\deg_Xp,-\deg_Yp$ with nonzero coefficients. Its zeros are simple
because substitution is an invertible change in the Laurent polynomial
ring with the two center variables, followed by localization and
separable factorization. Equivalently each such prime remains transverse
after adjoining the free circle parameter. But a finite subextension
of $L(z)/\C(w,\bar w)(z)$ is contained in an extension of the constants
$\C(w,\bar w)$ in the variable $z$. To see this, a rational function
algebraic over the smaller rational function field has only finitely many
conjugates under automorphisms of an algebraic closure of $L$ over the
smaller constants. Its normalized coefficients likewise have finite
orbits and are algebraic. Such a constant extension is unramified at
every finite separable prime in $z$. This contradiction proves the
lemma, the reverse inclusion being immediate.
\end{proof}

\begin{lemma}[Incidence dichotomy]\label{lem:free}
Let $E$ be a differential path field at a cut $C$ and adjoin a mark.
If its displacement is algebraic over $E$, the enlarged field is
$E(P)$ and finite. Otherwise the incidence is \emph{free}, in the sense that
\[
 E\otimes_{K_C}H\longrightarrow EH
\]
is injective and $EH/E$ remains a field after tensoring with any finite
algebraic extension of $E$. A single nonalgebraic mirror is free over
the bare center field.
\end{lemma}
\begin{proof}
In the finite case the derivatives preserve $E(P)$ by separability.
Differentiate the position in any direction with nonzero graph-coordinate
derivative and divide by that derivative, repeatedly, to recover every
jet. In the other case use $z=W-w$ as in Lemma~\ref{lem:constants}.
The phase operator $z\partial_w-z^{-1}\partial_{\bar w}$ annihilates
the position by the incidence equation and transversality. It kills
all individual jets and acts on the displacement by $-z$.
Thus in $E(z)$ and $L(z)$ for each finite $L/E$ its constants are
exactly $k=\C(W,\bar W)$. A list of elements of $\jfield$ independent
over $k$ stays independent over $L(z)$. Otherwise differentiate a
shortest relation normalized to have one coefficient one. Minimality
forces all coefficients into $k$. Since $z$ is transcendental over
$L$, expanding cleared expressions in a $k$-basis of $\jfield$ gives
both assertions. More explicitly one first joins the free variable
$z$ to $E$ over $K_C$, then joins $\jfield$ over $k$, and localizes.
For a nonalgebraic graph $\trdeg_{\C} H\ge3$, excluding finiteness over
$K_C$.
\end{proof}

We will use regularity of a free extension, namely geometric integrality
over its base. Disjointness from every finite algebraic extension gives a
domain after extending to an algebraic closure. Over an algebraically
closed base any further scalar extension preserves a domain, since a proposed
zero product of two nonzero finite sums would give a finite system of
coefficient equations and inequations solvable already in that base
by the maximal-ideal theorem. This also proves the assertion for
arbitrarily many jets by taking finite lists. In particular two separately
free marks over a background field, at possibly different cuts, are
jointly free in either order if they are in one order, by associativity
of tensor product and localization. If one becomes finite after the
other, the composite is finite over both separately marked fields.

\section{Algebraic choices and their signs}\label{sec:alg}

Write $\scl(K)=K^*/K^{*2}$ additively and $[a]$ for the class of $a$.
On a rational plane a class is specified by the prime factors of odd
order in a reduced fraction. We call their union the odd support and
represent the class by their square-free product. All constant factors
are squares. The discriminant class of a finite separable choice is the
class of the square of the Vandermonde product on its roots. It detects
the sign character, independently of the chosen primitive element.

\subsection{Degree and full symmetric group}

\begin{prop}\label{prop:group}
Let $M$ be an irreducible real algebraic mirror with a smooth real arc.
Write $d$ for its plane degree and $m$ for its multiplicity at either
circular point. The degree of a mark over
the center is $e=2(d-m)$. Its splitting group is $S_e$. The case $e=2$
consists of lines and circles. For $e\ge4$ the sign $\delta_M$ has an
odd component which is neither a line nor a circle. Distinct mirrors
of degree $e\ge4$ have different signs.
\end{prop}
\begin{proof}
Let $p(X,Y)$ define $M$ in the complex coordinates. Homogenization at
$[1:0:0]$ gives multiplicity $d-\deg_Xp$, and at $[0:1:0]$ gives
$d-\deg_Yp$. Reality interchanges the points, so both partial degrees
are $l=d-m$ and $d\le2l$. On the generic unit circle the extreme
Laurent exponents are $\pm l$. The equation is irreducible by the
invertible Laurent substitution used in Lemma~\ref{lem:constants}.
This proves the degree formula. Partial degrees $(1,1)$ give a line
or, by completing the product, a circle. The real arc excludes a point
circle. The quadratic assertion follows already by irreducibility.

Suppose $e\ge4$. We include details concerning multiple tangencies,
since one of the offsets can have two contacts above its general point.
At a generic point $P$ choose a unit normal $n$ on one irreducible
component of the normal cover. For any constant $s$ the curve traced
by $P+s n$ has the same normal. Its tangent derivative is
$(1-s\kappa)t$ in arclength. Constant curvature gives a line or a
circle by differentiating $P+n/\kappa$ when $\kappa\ne0$. Thus every
one of these offsets is moving and none is a line or a circle, by
translation back along the normal.

Let $D_s$ be the closure of the image of this component under
$(P,n)\mapsto(P+s n,n)$, retaining the oriented normal. Distinct $s$
give distinct $D_s$. Otherwise invariance under a nonzero translation
along $n$ would give infinitely many points for a generic fixed normal,
whereas the nonconstant normal map of a curve has finite fibers.
Forgetting the orientation identifies two distinct indices only by a
reversal, and there can be at most one rule $s\mapsto b-s$ for such
identifications. Indeed if normal reversal sends $D_s$ to $D_{s'}$,
translation gives $D_r\mapsto D_{s+s'-r}$ for every $r$. These statements
also cover an irreducible normal cover, in which case $b=0$.

For distinct points $P,Q$ on $M$, set $D=(Q-P)\cdot(Q-P)$.
The centers through the two points are
\[
 \frac{P+Q}{2}\ \pm\ \frac12\sqrt{\frac{4-D}{D}}\,J_0(Q-P).
\]
The radicand has a simple zero on $M\times M$. In fact the radius-two
circle at general $P$ has $e$ intersections counted with multiplicity,
since the two extreme coefficients do not vanish for generic coordinates
of $P$ on $M$. It misses the finite exceptional points of $M$, as
otherwise $M$ would be a circle. At a moving multiple root $Q$,
differentiating $D=4$ gives that $Q-P$ is normal at both points.
Thus $Q=P\pm2n$. At most one can occur generically, since equality
of the unoriented images at indices $0$ and $2$, or $0$ and $-2$,
requires different reversal rules. Such a contact is double, as a higher
contact would force constant curvature $\pm1/2$. Some other root is
simple. The ordered-pair incidence is consequently irreducible over the
generic pair. It accounts for all distinct sheets over a generic center, since a distinct isotropic pair cannot lie on a common unit circle, and the
center is algebraic over the pair. This proves double transitivity
(the orbits of ordered pairs correspond to the field factors after
marking two different roots).

At the generic center $P\pm n$ the contact at $P$ is ordinary double,
since $\kappa^2\ne1$ generically. Any other tangency there would have
the same normal by differentiation along the offset and so would be
at $P\pm2n$. As just proved this cannot happen for both signs. The
exceptional loci from a fixed singular point are unit circles, and a
root escaping to infinity requires a zero of an extreme coefficient,
an isotropic line. None contains this offset. At a center with just one
double root the local equation, after centering at the critical point,
is a square times a unit plus a transverse parameter. The parameter is
simple by moving the center normally. Taking its square root exchanges
exactly the two near roots, giving a transposition and odd discriminant
order. Double transitivity gives all transpositions by conjugation and
hence $S_e$.

For precision, the only possible nonlinear, noncircular components of
the discriminant away from the exceptional loci just described are the
two offsets. At a general point of such a component each ordinary double
contact contributes one to the parity. If two different mirrors have
the same sign, a shared odd offset forces both to be unit offsets of
this very curve, by its normal. In the notation above they can be
written as the unoriented images at indices $0,2$, with common offset
at $1$, after changing $n$ if necessary. The other offsets have indices
$-1,3$. The first is hidden by a second contact only if $b=-2$, and
the second only if $b=6$. If $b=-2$, index $3$ is distinct from
$1,-1$ and visible. If $b=6$ the same holds for $-1$. Otherwise both
are visible. For the sets of visible images $\{-1,1\},\{1,3\}$
to agree, either $-1$ and $3$ agree or both agree with $1$.
The former requires $b=2$, which identifies the mirrors themselves,
and the latter requires two reversal rules. This proves the last claim.
\end{proof}

\subsection{Transport of a plane class}

\begin{lemma}\label{lem:plane}
At a nonalgebraic mirror or at an algebraic mirror of incidence degree $e\ge4$,
if $[f(C)]=[g(C')]$ in the single incidence field, both plane
classes are zero.
\end{lemma}
\begin{proof}
Use square-free products $p_f,p_g$. On the pencil of centers
$C=P+(z,1/z)$ in complex coordinates the circle about a generic position contains none of the finitely
many singular points or crossings of the odd supports. Indeed the
position is not constrained to a fixed unit circle. A moving multiple
intersection with a component has $C-P$ normal to that component.
Differentiating $(C-P)^2=1$ in scalar-product notation also makes it
normal to the mirror. Thus the multiple root is fixed by
$\iota(z)=-\tau/z$. This argument is valid over an algebraic extension
of the individual differential field. Away from the fixed points every
root of each restriction is simple, so parity equality matches the
roots of $p_f$ with the reflected roots of $p_g$. At the fixed points
the multiplicities of the product are automatically invariant.
Consequently $J=p_fp_g$ satisfies \eqref{eq:rel}, with multiplier in the
individual field by Laurent division. For an algebraic mirror the
smooth real arc established in Section~\ref{sec:fields} allows us to
apply Theorem~\ref{th:rigid}. For a nonalgebraic mirror the same conjugation
and involution argument gives an invariant $JJ^*$, using the real
formal ordering for positivity. Remark~\ref{rem:offset} excludes it
unless it is constant. Thus both products are constant.
\end{proof}

\subsection{Powers and the norm needed for descent}

Call the supports of all real lines of one direction, or of all real
circles about one point, a \emph{pencil} in the rest of the proof.
The physical labels have real intercepts $c$ or real radii $R>0$. Distinct
members of a pencil can be interchanged. Their discriminants are
\begin{equation}\label{eq:quad}
 \delta_{L_c}=[(v-c)^2-1],\qquad
 \delta_{S_R}=[(s-(R-1)^2)(s-(R+1)^2)],\qquad s=w\bar w ,
\end{equation}
after a rigid motion. For a line this follows from its shift.
For a circle the multiplier $\lambda=e^{2\im\alpha}$ satisfies
\[
 \lambda+\lambda^{-1}=\frac{(s+R^2-1)^2}{R^2s}-2.
\]
The discriminant of this quadratic has the stated class, also at $R=1$
where $s$ splits into two isotropic lines. The nonconstant $\lambda$
has infinite multiplicative order. Distinct signs in the same pencil
are independent over $\F_2$, since the largest $c+1$ or the largest $R+1$
in a nonempty finite subset occurs once. The outermost component also
identifies the direction or the center. In particular a nonempty sum in
a pencil cannot equal the sign of a support outside it, by
Proposition~\ref{prop:group} and \eqref{eq:quad}.

\begin{lemma}[Power norm]\label{lem:norm}
Let $H$ be the quadratic field of a power $T_D^n$, $n\ne0$, over the
two cut fields $K_0,K_1$. Suppose $a$ is a plane class on the first cut
and its norm to the second, taken in $H/K_1$, belongs to the span of
signs in one pencil, possibly empty. Then the norm class is zero.
In coordinates adapted to $D$, the odd support of $a$ consists of
lines $v=\lambda$ in the line case, or of components of $w\bar w=\lambda$
in the circle case. These intercepts or squared radii $\lambda$ may
be complex. At $\lambda=0$ either isotropic axis can occur separately.
The conclusion applies in either direction.
\end{lemma}
\begin{proof}
For a horizontal line work over $\overline{\C(v)}$ with fiber coordinate
$u$. The norm has, modulo two, the two translates of the finite odd root
set of $a$ by $\pm h$, $h=2n\sqrt{1-(v-c)^2}$. If the set is nonempty,
in each orbit of the translation by $2h$ that meets it, the two extreme
endpoints left by taking the symmetric difference differ by $2jh$ for
some integer $j\ge1$. On a parallel-line pencil there are no finite
fiber roots. In a different line pencil all roots have the same slope
as affine functions of $v$. In a circle pencil every fiber root has
leading term $\pm\im v$ at infinity, including those of a radius-zero
factor. Differences therefore have linear coefficient of magnitude
at most two, whereas $2jh$ has coefficient of magnitude $4j|n|$.
No such pair is possible.

For a circle work over $\overline{\C(s)}$ on $w\ne0$, $\bar w=s/w$.
The two root sets are multiplied by $\lambda^{\pm n}$.
A nonempty set would leave a pair with ratio $\lambda^{2jn}$,
$j\ge1$, by the same endpoint argument. At $s=\infty$ the two
multipliers $\lambda,\lambda^{-1}$ have orders $1,-1$. On any real
line the nonzero roots have growth $s^{1/2}$ by the quadratic in $w$.
On a circle about another point $a_0\ne0$, the equation is
\[
 -\bar a_0 w^2+(s+|a_0|^2-r^2)w-a_0s=0,
\]
so the growth exponents are $0,1$, including $r=0$. Concentric circles
give no roots on this generic fiber. No ratio can have the required
order of magnitude at least two.

We have excluded every odd factor meeting the generic affine line
fiber, respectively the punctured circle fiber. A surviving line-case
class depends only on $v$. In the circle case it is a function of $s$
times a power of $w$ modulo squares, since $\bar w=s/w$. Factoring
these one-variable functions over $\C$ imposes no reality condition
on their roots. The norms
of such functions are squares, including the norm $w^2$ of the shifted
coordinate. This proves the assertion.
\end{proof}

In particular equality of two plane classes across a power implies the
support restriction on both by taking norms. Together with
Lemma~\ref{lem:plane} this gives precisely the two kinds of interchange
for distinct algebraic signs. The stronger norm assertion matters because
a square root may already have been adjoined farther along the path.

\section{The four-sheet sign calculation}\label{sec:four}

For an incidence of degree four, fixing one root leaves $S_3$
acting on the other three. In comparing two such fields a sign
can remain on the shared cut. The particular test needed is
\begin{equation}\label{eq:sign}
 \delta_M(C)+\delta_M(R_PC)+\delta_M(R_QC)\ne0
       \quad\text{in }\scl(K_C(P,Q)),\qquad P\ne Q ,
\end{equation}
where $R_P$ is \eqref{eq:mirror}. We prove it by finding a unit circle
with at least triple contact and separating the near roots there.

\subsection{Finding a finite contact}

\begin{lemma}\label{lem:osc}
Every real irreducible mirror with $e=4$ has a point on its
normalization with finite image, immersed nonisotropic branch and
$\kappa^2=1$. The contact with the corresponding unit circle has
order three or four.
\end{lemma}
\begin{proof}
Here the position coordinates $X,Y$ each have degree two as functions
on the compact surface of branches, since the defining equation has
partial degrees $(2,2)$. This includes precisely $(d,m)=(2,0),(3,1)$
and $(4,2)$. It is convenient to allow $X$ and $Y$ to reach infinity
separately, using $\PP^1\times\PP^1$.

We record elementary facts about this model. Completing the square in
$Y$ makes the field a quadratic extension of $\C(X)$ by the square
root of a binary quartic (the discriminant of the bihomogeneous
equation). There are two or four odd roots, since there must be some
and their number is even. Each gives exactly one simple ramification
point. With two, moving them to zero and infinity gives the rational
parameter $\sqrt X$ after the coordinate change. With four the genus
is one, since lifting a triangulation with the branch values among the
vertices doubles edges and faces and loses one vertex per branch
value, giving Euler characteristic $4-4=0$. The same count for the other
degree-two projection gives the same ramification count.

The model with four branch values is nonsingular. Indeed near a
singular point, moving the fiber coordinate if needed makes the leading
quadratic coefficient a unit (no entire fiber is a component).
Completing the square then gives $v^2=D(u)$ with a multiple zero of
the discriminant. A quartic with such a zero cannot have four odd
roots. In the rational case a double zero gives two immersed branches
and a triple zero a cusp. A zero of order four would give a square.
If both projections ramify at the same point, the model must be
singular there, since at a smooth point one of the two ambient
coordinates is a local parameter. Thus there is at most one common ramification of $X,Y$, necessarily an
ordinary cusp. At such a finite point one can write
$X-X_0=t^2$, $Y-Y_0=bt^2+ct^3+\cdots$ with $bc\ne0$.
The nonzero quadratic coefficient follows from degree two, and the
cubic coefficient from the completed square. Nodes are counted branch
by branch.

For any local parameter the squared curvature is
\begin{equation}\label{eq:kappa}
 K=-\frac{(X''Y'-X'Y'')^2}{4(X'Y')^3}.
\end{equation}
This is the ordinary determinant formula in complex coordinates.
It is nonconstant, since on a real arc constant squared curvature would
give constant signed curvature and hence a line or circle. At a finite
ramification of just one coordinate \eqref{eq:kappa} has a pole of
order three, and at a finite cusp one of order two by the preceding
expansion, in which the numerator before squaring has order two and the
product in the denominator before cubing has order two. At a common pole of orders $p,r$ it tends to zero, since
the order is at least $p+r$. When only $Y$ has a pole of order $r$
and $X-X_0$ has order $a$, its order is $r-a$ with nonzero leading
coefficient, by direct substitution. Here $a,r\in\{1,2\}$.
The case $a=r=2$ would be a common ramification and so would its
distinct conjugate with $X$ infinite, which is impossible.

At a remaining candidate at infinity put $t=1/Y$ and
$X=X_0+A t+D t^2+E t^3+H t^4+\cdots$. Then
\[
 K=\frac{(X'+tX''/2)^2}{(X')^3},\qquad K(0)=1/A .
\]
If $A=1$ the linear coefficient is zero, the quadratic one is
$3(E-D^2)$, and, if it vanishes, the cubic one is $8(H-D^3)$.
The last two cannot both vanish. Otherwise the curve agrees with
$X=X_0+t/(1-Dt)$ through order four. Substitution of this rational
function and $Y=1/t$ into the bidegree equation, followed by
multiplication by $(1-Dt)^2t^2$, gives a polynomial of degree at
most four vanishing to order at least five. This would give a
component of bidegree $(1,1)$. Thus a contribution at such a pole
has order two or three.

For a conic neither circular point is present and all poles are common,
so some preimage of $1$ is finite. For a circular cubic the leading
part is $XY(aX+\bar aY)$ with $a\ne0$ up to a real factor. The three
infinite directions are simple, giving one common simple pole and
two separate simple poles. If there is a solution at infinity, both
separate poles contribute by conjugation and neither coordinate
ramifies there. All ramification is then finite. Even in the rational
cuspidal case the pole degree of $K$ is at least $2+3+3=8$, greater
than the possible contribution six. If neither contributes there is
nothing to check.

For a bicircular quartic the leading part is a multiple of $X^2Y^2$.
The pole sets are disjoint (the coefficient of $X^2Y^2$ excludes
$(\infty,\infty)$). If either pole divisor is double, both are double
by reality and neither contributes. Otherwise there are four simple
poles. Let $j$ count those where the finite coordinate ramifies.
They contribute poles of order one to $K$ instead of the order three
of a finite simple ramification. In genus one the pole degree is
$24-2j>3(4-j)$. In genus zero without a cusp it is $12-2j$,
again sufficient if $j>0$. For $j=0$ equality of the two counts would
require order three at all four poles.

Here is a direct exclusion of this equality. Translate the coordinates
to remove the two cubic coefficients and normalize the leading one.
With $a,b\ne0$, $b=\bar a$, the equation takes the form
\[
 (X^2-a^2)(Y^2-b^2)+LXY+MX+NY+D_0=0 .
\]
The roots at $Y=\infty$ are $\pm a$, necessarily distinct since a repeated
root there would give either a double pole or a singularity there and
also at its conjugate, impossible by the discriminant count.
Requiring $A=1$ at both gives $L=-2,N=0$ from the linear term
after multiplication by $t^2$. Reality gives $M=0$.
At $X_0=a$ the next coefficients give $D=(1-D_0)/(2a)$ and $E=b^2$.
Order three requires $(1-D_0)^2=4a^2b^2$. But the discriminant in $X$
divided by four is
\[
 a^2(Y^2-b^2)^2+(1-D_0)(Y^2-b^2)+b^2 ,
\]
now a square, contrary to irreducibility.

It remains to treat the rational cusp. It is finite since there cannot
be two conjugate cusps. For $j=0$ the pole orders of $K$ are $2,3,3$.
If all eight zeros of $K-1$ are at infinity, conjugation and the bound
of three at each force two conjugate pairs of order two. On the parameter
sphere write $K=P^2/D_8$ in homogeneous coordinates, with $P$ of degree
four and $D_8$ of degree eight. This is possible because every zero of
$K$ has even order, by \eqref{eq:kappa} at the remaining finite points
and the nonzero limits at infinity. Then $P^2-D_8=Q^2$ for another
binary quartic. The coprime factors $P\pm Q$ of $D_8$ would partition
$2,3,3$ into two sums of four, impossible.

Finally $j>0$ in the cuspidal case means $j=2$ by conjugation and the
two remaining ramification points. Put the cusp at parameter infinity,
the other critical point of $X$ at $1$ and that of $Y$ at $0$.
Conjugation on this parameter is $t\mapsto1-\bar t$ by the three
specified values. Subtract the two cusp coordinates. The degree-two
functions have double zeros at infinity. The poles of $X$ include
$0$ and their midpoint is $1$ by differentiation of the reciprocal
quadratic. Thus
\[
 X=\frac{a}{t(t-2)},\qquad Y=\frac{\bar a}{(t-1)(t+1)} .
\]
At $t=-1$ the coefficient of $1/Y$ in $X-X(-1)$ is
$(4a/9)(-\bar a/2)=-2|a|^2/9\ne1$. The conjugate pole also fails.
This finishes every case.

A finite solution away from the poles of $K$ is immersed with nonisotropic
tangent. Matching the signed curvature gives contact at least three.
A unit circle has bidegree $(1,1)$, and the restriction of the equation
to it has degree at most four after clearing denominators. This bounds
the order by four, also at a nodal branch.
\end{proof}

\subsection{The local discriminants}
Move the point to zero and the center to $(0,1)$ by a complex orthogonal
change of frame. In Cartesian coordinates the branch is
\[
 y=1-\sqrt{1-x^2}+b_0x^k+O(x^{k+1}),\qquad b_0\ne0,\quad k=3,4.
\]
Take $x=\epsilon t$ and
$C=(b_0\epsilon^{k-1}a,1+b_0\epsilon^k b)$.
The incidence equation, divided by $-2b_0\epsilon^k$, has leading
part $t^k+at-b$. For two independent parameters $p,q$ choose the
leading data
\[
 a=-(p^{k-1}+p^{k-2}q+\cdots+q^{k-1}),\qquad b=p^k+ap.
\]
The two simple roots $p,q$ lift by formal implicit solution. This
realizes the generic ordered pair because $a,b$ are independent since $p,q$
are algebraic over them, and the ordered-pair field is irreducible.
At a lifted root, the tangent scalar product
$(C_x-x)+(C_y-y)y'$ has leading term
$b_0\epsilon^{k-1}(a+kt^{k-1})$. Hence the reflected data are
\[
 a'=-a-2kt^{k-1},\qquad b'=-t(a+(2k-1)t^{k-1}).
\]
The sign class has leading part the discriminant of the displayed
degree-$k$ polynomial, up to squares. Indeed the $k$ local parameters
have differences $\epsilon(t_i-t_j)+O(\epsilon^2)$ and their
Vandermonde squared gives this leading coefficient. Any remaining
sheet has multiplicity one, since the total degree on the compactified
circle is four. It therefore lifts singly, even if at infinity or on
another branch of a node. One can equivalently use a separating local
coordinate on the normalization, as the permutation sign on the sheets
is exactly that on the cluster. This reasoning also applies to both
reflected centers.

For $k=3$ the third root is $-p-q$, so the input discriminant is a
square. Substitution gives
\[
 -4(a')^3-27(b')^2=(a+3t^2)^2(4a+21t^2).
\]
The remaining product modulo squares, up to a constant, is
$(4p^2+4pq-17q^2)(17p^2-4pq-4q^2)$.
Both quadratics have distinct roots and no common root, since their difference
is $13p^2-8pq+13q^2$, with no real projective roots, whereas the
quadratics split over the reals.

For $k=4$ the residual quadratic after removal of $p,q$ is
$t^2+(p+q)t+p^2+pq+q^2$. Its discriminant contributes the factor
$3p^2+2pq+3q^2$ up to sign. Now
\[
 -27(a')^4-256(b')^3=-(a+4t^3)^2 F(t),\quad
 F(t)=27a^2+392at^3+1424t^6 .
\]
For $a=-(p+q)(p^2+q^2)$ put $H=(3p^2+2pq+3q^2)F(p)F(q)$.
It suffices to follow the
residual quadratic alone. Set $q=1$ and $g=3p^2+2p+3$. Modulo $g$ we
have $a=2p(p+1)/3$, $(p+1)^2=4p/3$, whence
\[
 F(1)=27a^2+392a+1424\equiv \tfrac{704}{9}(p+15)\pmod g.
\]
Neither nonreal root of $g$ is a zero of $F(1)$. Interchanging $p,q$
gives the same conclusion for $F(p)$ by homogeneity. Thus each of the
two lines of the residual discriminant occurs exactly once in $H$.
A square Laurent series has square leading coefficient. This proves \eqref{eq:sign}.

\section{Specializing a nonalgebraic impact}\label{sec:spec}

For an algebraic mark, a conjugate gives a second sheet over the
same center. For a nonalgebraic mark we will produce a second choice by
bringing two nearby intersections together. The distinction is that
the second choice can now be transcendental over the first.

The difficulty with smooth mirrors is that an individual jet field
may have arbitrarily large transcendence degree. We will only compare
finite lists at a time. This section explains how a dependence between
marks can be tested at an ordinary tangency even when none of the
original impacts is tangent.

\subsection{Taylor translation and folds}

For commuting derivatives with common constants $\C$, the matrix of all
derivatives of a finite $\C$-independent list, including the row of
order zero, has full column rank. Otherwise differentiate a shortest
column relation with one coefficient normalized to one and subtract
the next row's relation. All coefficients must be constant, contradicting
the row of order zero. Thus Taylor translation of the list preserves
linear independence over any extended field of coefficients. Applied to
monomials this proves that a recentered nonalgebraic graph is still
nonalgebraic over any enlarged constant field. Two jets at a generic
point and at its translate by a free parameter have the independent
product of their individual fields. Indeed expand a proposed relation
as a linear combination of independent elements evaluated at the
translated point, with coefficients at the first point. The same
argument works if the increment is a nonconstant series of positive
order, by injectivity of substitution.

For a generic graph point $P$ and a choice of unit normal $n$, the
tangent center $C_*=P+n$ moves with derivative $(1-\kappa)t$. We
choose ordinary tangency, $1-\kappa\ne0$. For a nonalgebraic graph
both choices are ordinary and $C_*$ is a generic plane point by
Remark~\ref{rem:offset}. For a local graph coordinate $x$ let
\[
 F(x,C)=(P(x)-C)\cdot(P(x)-C)-1.
\]
At the tangency $F=F_x=0$, $F_{xx}\ne0$ and $F_C\ne0$.
Solve $F_x=0$ for $x_*(C)$ and write
$F=F(x_*(C),C)+(x-x_*(C))^2 U(x,C)$ with $U$ a unit.
Taking a square root of $U$ gives the marked incidence the coordinates
\begin{equation}\label{eq:fold}
 (s,r)\longmapsto(s,r^2),\qquad r^2=D(C)=-F(x_*(C),C),
\end{equation}
where $s$ is a coordinate along the offset. All these operations use
formal series over an algebraic extension of the coefficients.
In particular implicit solutions are obtained recursively by dividing
at every order by the nonzero linear coefficient. The two contacts on
one circle differ in graph coordinate to first order in $r$. On the
marked space one may equally use graph position and the tangential
component $\nu=(C-P)\cdot t$, since $\nu$ is a unit times $r$.

We describe explicitly a specialization convention used below.
At an ordinary tangency of a nonalgebraic mark, take the individual
jet field with the chosen normal, and join a background differential
field $E$ over the generic center $C_*$. Choose a transcendence basis of
$E/K_{C_*}$ independent over the tangent data and any compatible
algebraic branches. Recenter the graph by a tangential increment $s$
and vary $\nu$ from zero. Transport $E$ by its two-variable Taylor
homomorphism in the increments of $C$. The result embeds the free
incidence with this background. Here and below embedding can be checked
on finite subfields by observing that the residue at $\nu=0$ gives the original
tangent data and independent relative basis values by further setting
$s=0$. The vanishing angle supplies one more independent variable.
Indeed lifts of algebraically independent residues together with a
nonzero element of positive order are independent, by comparing the
lowest power. This recovers the full dimension of the free product.
For algebraic entries one first includes the finite equations and
their coefficients, clearing denominators. A nonzero kernel of a
specialization of a finitely generated domain lowers transcendence
degree, since lifts of an independent list in the quotient together with a
nonzero element of the kernel are independent by dividing a putative
relation by its lowest power of that element. This proves the stated
dimension test. The individual incidence is geometrically integral
over the center, so the product to which the test applies is a domain.

Two nearby marks of the same nonalgebraic graph on this circle give
the freely joined two incidences. In fact their individual jet fields
are independent by Taylor translation, and the common center is finite
over their two positions by the two-point formula. For finite
truncations of individual dimensions $h_1,h_2$ the dimension is
$h_1+h_2=(h_1+1)+(h_2+1)-2$. The background basis is still independent
over these two marks. To check this, clear a relation and take the lowest
order in $\nu$, then in $s$. The coefficients of the near marks use
only the original tangent data and algebraic extensions of them,
whereas the initial background basis is independent over those data.
In particular the second position is transcendental over the first
incidence with background, since its two coordinates add two dimensions over
the first individual field and the common center adds only one.

\subsection{A comparison at a tangent center}

\begin{lemma}\label{lem:compare}
Let $C,C'$ be two sets of phase coordinates in $E$, related by an
invertible differential change of coordinates. Let $P,Q$ be nonalgebraic
marks separately free over $E$ at $C,C'$, respectively. Suppose the
joint field is finite over both singly marked fields. Assume that
$C'=C$ or that $C'$ is given by an algebraic local change of center
coordinates, finite in both directions. The following conclusions hold.
\begin{enumerate}
\item If $C'=C$, the marks coincide.
\item If the change is defined over a field $E_0\subset E$ finite over
both center fields, then $Q$ is algebraic over $E_0(\jfield_P)$.
\end{enumerate}
The same assertions hold for abstract fields with the two indicated
free products and finite inclusions, provided the graph and phase
differentiation identities hold.
\end{lemma}

\begin{proof}
Specialize $P$ by \eqref{eq:fold} with the background $E$ as above.
Use Laurent series in $r$ with coefficients in an algebraic closure
of the fraction field of the series in $s$. For the finite extension
we may use fractional powers of $r$. To recall why, a finite extension
of a complete Laurent field with algebraically closed residue field in
characteristic zero is obtained by a root of the parameter. In the
extended discrete valuation, with uniformizer $\pi$, write $r=\pi^e U$.
The unit has an $e$th root by successive coefficient solution, so one
can use $r^{1/e}$ as uniformizer and expand every element by subtracting
successive residue coefficients. For the discrete valuation assertion
take the integral closure of the power series valuation ring. Finiteness follows since a basis of integral elements and its trace-dual
bound it between two finite free lattices. Its localizations at maximal
ideals are discrete valuation rings. Indeed in a one-dimensional
Noetherian normal local domain with maximal ideal $\mathfrak m$,
choose $0\ne x\in\mathfrak m$ and the least $j$ with
$\mathfrak m^j\subset(x)$. For $y\in\mathfrak m^{j-1}\setminus(x)$,
$y/x$ sends $\mathfrak m$ into the ring but cannot send it into
$\mathfrak m$ by the determinant equation for an endomorphism of a
finite module and normality. Thus $(y/x)\mathfrak m$ is the unit ideal
and $\mathfrak m$ is principal. The integral closure is complete as a
finite module, and distinct local factors would split off idempotents
by lifting them modulo the parameter, impossible in a field.
These facts justify the expansions. Off the fold the two phase
derivatives and the two parameter derivatives are related by an
invertible change of basis. In the algebraic extension the transported
derivatives agree with termwise differentiation by uniqueness of the
separable lift.

Write $C'_0(s)$ for the limiting center. It is a nonalgebraic
parametrized curve even over the enlarged coefficient field. For $C$
this follows by Taylor independence and recovery of $P$ from its
offset. For $C'$ it follows by finiteness in both directions, since the
coefficients defining the algebraic change are over the original
constants, and the generic centers avoid their exceptional loci.
In particular neither coordinate is constant. The coordinates of
$Q$ have phase differential of rank one. To exclude a pole, suppose first that
$Q_1-C'_1$ has a pole. Then $Q_2-C'_2$ has positive order by
incidence in complex coordinates. In
$\partial_r Q_1\,\partial_s Q_2-\partial_s Q_1\,\partial_r Q_2$
the first product has strictly smaller order and nonzero leading
term. The other pole is excluded symmetrically. A constant limiting
position would put $C'_0$ on a fixed unit circle, also impossible.

Choose a regular projection $(X,Y)$ of the limiting mark with
$\partial_s X_0\ne0$. The full mark then satisfies the recentered graph equation
\begin{equation}\label{eq:restore}
 Y=\sum_{j\ge0}\frac{(\mathcal L^jY_0)}{j!}(X-X_0)^j,\qquad
 \mathcal L=(\partial_s X_0)^{-1}\partial_s .
\end{equation}
The right side has differential proportional to $\dd X$ by direct
differentiation. Both sides are killed by
$\partial_r-(\partial_r X/\partial_s X)\partial_s$.
On a difference of first positive order $\gamma$ the first term has
order $\gamma-1$ while the correction has higher order, proving
uniqueness. Successive divisions of $\partial_s$ derivatives by
$\partial_s X$ recover the corresponding jets. This argument works
with any regular graph projection, including after a change of axes.

The limiting intersection must be tangent. Otherwise change $r$ to
$-r$ in \eqref{eq:fold}, choosing an extension to the fractional
parameter. This fixes $C$, all of $E$ and the residue graph
\eqref{eq:restore}. Transverse implicit uniqueness fixes $Q$ and
all its jets. Since the joint field is finite over the second marked
field, the other near $P$ would be algebraic over the original joint
field. This contradicts the independence of the nearby positions
just proved.

At tangency $Q_0-C'_0$ is one of the two unit normals to $C'_0$,
by differentiating incidence. Hence $Q_0$ and all its graph derivatives
are recovered algebraically from the jets of $C'_0$. The contact is
ordinary, since if its curvature in the chosen normal were identically one,
the center offset would be stationary. This also follows by
differentiating the offset and using that both curves move.
Consequently the two possible near solutions have expansions from
\eqref{eq:fold} with coefficients algebraic over the initial $P$
tangent data and $E_0$ at the tangent center. No additional background
basis is needed. That basis of $E/E_0$, transported by Taylor series,
is independent over the field generated by $E_0,\jfield_P,Q$ in this
expansion, by the same lowest-order comparison in $r,s$.
Since $Q$ was algebraic after adjoining the basis and an algebraic
extension, it was algebraic already over $E_0(\jfield_P)$.
This proves the second assertion.

In the identity case $Q_0$ is either $P_0$ or its antipode
$P_0+2n$ on the tangent circle. In the first case the restored graph
is the original one, and the other near root is transcendental over
the first marked field. Hence $Q=P$. In the antipodal case the restored
graph is the offset $P+2n$ with its full jets. Its arclength derivative
with respect to $P$ is $(1-2\kappa)t$, generically nonzero since
constant curvature would make $P$ algebraic. Reversing the offset
shows that this graph too is nonalgebraic. Its unit offset toward
$P+n$ is precisely the original moving offset. Thus the two smooth
discriminant equations cut out the same germ in the center plane and
differ by a unit. After extending the coefficient field this unit has
a formal square root. By \eqref{eq:fold} both near antipodal solutions
are therefore genuine two-variable series on the original fold cover.
We can use the original graph position and $\nu$ as coordinates there.

Hold the original marked point fixed and
vary its angle $\nu$. The selected point on the antipodal graph must
move, since two fixed distinct positions allow only finitely many centers.
Its graph increment thus has positive finite order. Taylor independence
on this offset gives two independent position coordinates over the
initial individual field, whereas the varying center supplies only one.
The background basis remains independent by lowest order
as before. This contradicts finiteness and excludes the antipode.
\end{proof}

\begin{cor}\label{cor:equal}
For two separately free end marks over a path field $E$, failure of joint
freeness implies $E(\jfield_A)=E(\jfield_B)$.
\end{cor}
\begin{proof}
Both extensions to the joint field are finite by Lemma~\ref{lem:free}.
A distinct conjugate of $B$ over $E(\jfield_A)$ would be another free
mark over $E$ on the very same center as $B$, with joint field finite
over each singly marked field by transitivity of algebraicity and
finiteness of the two extensions. The graph identities survive
conjugation by unique extension of derivations. Lemma~\ref{lem:compare}
forces equality. Thus the degree is one in each direction.
\end{proof}

\section{Switching an intervening choice}\label{sec:switch}

Suppose a mark at one end determines the mark at the other end once
the middle is fixed. Changing the first middle mark while holding the
far end fixed would then give a correspondence between two copies of
the near end. We test this correspondence at a fold.

Consider a reduced path $A M U B$ with nonalgebraic ends and put
$G=E_U$. At the cut $C$ between $M$ and $U$ let $H$ be the field
of $M$ read backwards, and put $E=GH$. Suppose
\begin{equation}\label{eq:depend}
 E(\jfield_A)=E(\jfield_B),\qquad
 A,B\text{ separately free over }E .
\end{equation}
Suppose also that $B$ is free over $G$, and that either $H$ has
a distinct conjugate choice over $G$ or $M$ is nonalgebraic and
free over $G(\jfield_B)$. In the algebraic case the conjugate choice
means another embedding of the sheet field, possibly with the same
image field. These hypotheses will all follow from shorter paths.

Select that conjugate in the algebraic case, and otherwise take a
second freely joined copy $H'$ over $K_C$. The new choice fixes
$G,\jfield_B$, by regularity in the finite case and by the free
product in the other. Denote the two incoming centers before $M$ by
$C_-,C_+$, and the transported mark by $A'$. In particular the two
copies of $A$ have the same individual jet relations. With
$\widetilde E=GHH'$ we have
\begin{equation}\label{eq:switched}
 \widetilde E(\jfield_A)=\widetilde E(\jfield_{A'})
                        =\widetilde E(\jfield_B).
\end{equation}
Each mark is free over $\widetilde E$. This is scalar extension of
a regular incidence in the algebraic case. In the other case join
$H'$ freely to the first field in \eqref{eq:depend}, or $H$ freely
to its switched copy, using the equality over $\jfield_B$ to compare
the two products. These constructions respect differentiation in
the coordinates of $C$ by the chain rule on each factor.

\subsection{The two choices at grazing}
On the marked double cover \eqref{eq:fold} of $M$ let $T$ mean
reflect at the selected mark, then select the other near mark on
the resulting circle. Reflection at the mark negates $\nu$ and
exchange of the two roots also negates it to first order. Consequently
in the fold coordinates
\begin{equation}\label{eq:unip}
 T(s,r)=(s+c(s)r+O(r^2),\,r+O(r^2)),\qquad c(s)\ne0 .
\end{equation}
Indeed the center displacement is $-2\nu t$, a nonzero first-order
displacement along the moving offset. For a line or circle choose an
ordinary side of tangency, including the outer offset when its radius
is one. The two choices of a power are the opposite advances. Thus the
map from $C_-$ to $C_+$ near grazing is the projection of $T^{2n}$
with $n\ne0$, where $n=1$ for a single higher-degree or nonalgebraic
mark, up to reversing the choice of $T$. For higher degree the two
near marks realize the generic ordered-pair field by double
transitivity. For a nonalgebraic mirror this is the independent
two-mark construction of Section~\ref{sec:spec}.

We will use the following elementary unipotence observation. A formal
ideal invariant under a nonzero power of $T$ is invariant under $T$.
On each finite Taylor quotient substitution by $T$ is unipotent,
by \eqref{eq:unip} on linear forms and its symmetric powers on the
graded pieces. It is a polynomial in its given power by the finite
binomial expansion for the root with eigenvalue one. Invariance thus
holds to every order, hence in the complete ring. In the applications
one can use principal ideals, which are closed since multiplication
by a nonzero series increases order by exactly its own order. The
same argument applies to a regular distribution by using its linear
equations in the tangent bundle at the zero section. The tangent
lift again has unipotent linear part.

\subsection{A marked conormal}

\begin{lemma}\label{lem:conormal}
Under \eqref{eq:switched}, if $M$ is algebraic or $\jfield_A$ has
infinite transcendence degree, the comparison $C_-\mapsto C_+$ carries
the tangent to the unit circle about the mark $P$ of $A$ to the tangent
to the unit circle about the mark $Q$ of $A'$.
\end{lemma}
\begin{proof}
For algebraic $M$ take $E_0=HH'$, finite over both incoming center
fields. Lemma~\ref{lem:compare} gives algebraicity of $Q$ over
$E_0(\jfield_A)$. Vary $C_-$ on its circle with $P$ and all its jets
fixed. The elements of $E_0$ then vary algebraically in the circle
parameter, since at the generic point their separable equations lift uniquely
under Taylor translation. The same holds for $Q$. If the latter moved,
its two coordinates on the recentered nonalgebraic graph would be
independent over the initial coefficients by Taylor independence.
This contradicts algebraicity over one variable. Thus $Q$ is fixed
along this variation, proving the assertion.

For infinite transcendence degree use differentials relative to
$\widetilde E$ in the common field $\widetilde F$ of
\eqref{eq:switched}. These are generated by symbols $\dd f$ with
linearity and the product rule, killing the base. Differentials of a
transcendence basis form a basis by separability. Write $P=(x,f(x))$
and $f_i=f^{(i)}(x)$. The elements $x,f_0,f_1,\ldots$ are algebraically
independent, since a first algebraic dependence would express all higher
derivatives in the finite field of the first dependent jet by implicit
differentiation. By freeness the only relative differential relation
is the differentiated incidence at fixed center. Hence
\[
 \theta_i=\dd f_i-f_{i+1}\dd x,\qquad i\ge0,
\]
form a basis. Indeed the coefficient of $\dd x$ in incidence after
this replacement is $2D_0\ne0$. For a phase derivative $\partial$
the rule $\nabla_\partial\dd f=\dd(\partial f)$ with the Leibniz rule
on coefficients is well-defined since the derivative preserves the
base. It gives
$\nabla_\partial\theta_i=(\partial x)\theta_{i+1}$.
The corresponding basis $\eta_i$ of $A'$ satisfies the same rule
with its graph parameter $y$ in place of $x$.

Write $\eta_0$ as a finite sum of $\theta_i$ with largest index $j$.
Use a phase derivative with $\partial y\ne0$ and $\partial x\ne0$,
possible by taking a generic constant combination. Successive application
shows $\eta_i$ has largest index $j+i$ with nonzero top coefficient.
Since the $\eta_i$ span, $j=0$. The derivative of the resulting
proportionality, compared in the $\theta_1$ coordinate for both phase
derivatives, gives $\dd_{\rm ph}y$ proportional to $\dd_{\rm ph}x$.
The kernel of the latter is precisely
$\ker((C_--P)\cdot\dd C_-)$ by incidence, and similarly on the other
side. This proves the conormal assertion.
\end{proof}

\begin{lemma}\label{lem:isometry}
The conclusion of Lemma~\ref{lem:conormal} is impossible.
\end{lemma}
\begin{proof}
The conormal identity holds throughout the formal variation. Hence
the comparison maps a germ of a unit circle to a unit circle because the
second marking is constant along the first circle, by the differential
identity. The radius direction is generic over the comparison data
by freeness of $A$, so the squared curvature identity holds for all
generic unit directions, including both choices of the normal.
Let $L$ be the phase derivative of the comparison and $H$ its second
derivative. For a unit tangent $v$ the two input accelerations are
$\pm J_0 v$. Put
\[
 D_\pm=\det(Lv,H(v,v)\pm LJ_0v).
\]
The two output equations are $D_\pm^2=((Lv)\cdot(Lv))^3$.
Since $D_+-D_-=2\det L=2$ by \eqref{eq:D}, we have $D_+=1,D_-=-1$.
Thus $((Lv)\cdot(Lv))^3=1$ on the irreducible unit conic.
The quadratic form is a constant times the original one, and the
determinant gives that the square of the constant is one. Hence
$L^tL=I$. This proof also works on complex conjugate sheets.

Pull back the center metric tensor to the fold cover. The comparison
preserves it, and therefore so does $T$ by unipotence. In detail, on
finite jets of covariant tensors the induced map has graded pieces
given by tensor and symmetric powers of the unipotent linear part.
The same polynomial-root argument applies to a fixed vector.
Away from the fold, preservation by $T$ says exactly that a single
reflection is orthogonal in center coordinates. The last entry of
\eqref{eq:D} cannot vanish identically as a function of $h$ for
any $\kappa$. This contradiction proves the lemma.
\end{proof}

\section{Two nonalgebraic mirrors of finite end dimension}\label{sec:two}

Suppose now $M$ is nonalgebraic and $h=\trdeg_\C\jfield_A<\infty$.
By \eqref{eq:depend} the individual field of $B$ also has dimension $h$,
since each free mark contributes $h-1$ dimensions over the center.
The proof in this case uses \emph{both} unit offsets. This will let
us exclude a rational direction field without any growth assumption
on its coefficients.

\subsection{Taylor translation at a grazing middle contact}\label{sec:translate}

Take a generic ordinary tangency of $M$ on the middle center $C$.
Let $T_0$ be its individual field with the chosen unit normal. In the
residue join $G$ independently over the tangent center as in
Section~\ref{sec:spec}, and then join $B$ freely at its own cut. Write
\[
 E^0=T_0G,\qquad F^0=E^0(\jfield_B),\qquad
 \trdeg_{E^0}F^0=h-1>0 .
\]
Here $h\ge2$ by nonalgebraicity. Vary the graph coordinate of $M$ by
$s$ and its tangential incidence component $\nu$ from zero,
transporting $G,\jfield_B$ by Taylor translation in $C$. The incoming
center $C_-$ at $\nu=0$ is the same moving tangent center. The
expression for $A$ from \eqref{eq:depend} is meromorphic in these
parameters. Its limiting position exists and moves, by the pole and
constant-position arguments of Lemma~\ref{lem:compare} applied to this
nonalgebraic offset. Formula \eqref{eq:restore} restores its graph.

We need this graph at the original generic position $s=0$. We will
also need to know over which field a relation can specialize when the
position moves. These questions are linked. A leading coefficient in
$\nu$ could in principle vanish or have a pole at $s=0$, and adjoining
all series in $s$ could destroy independence. We give the field argument
in three steps.

\paragraph{1. The tangential derivation.}
In these three steps write $T=T_0$ for the field of tangent data,
$C_*=P+n$ for the tangent center of $M$, $K=K_{C_*}$ and
$L=G(\jfield_B)$. Thus $F^0=TL$ in the chosen compositum over $K$.
On $T$ let $\delta$ be differentiation in the graph coordinate translated
by $s$, extended to the unit normal. On $L$ prescribe
\begin{equation}\label{eq:tangentder}
 \delta b=\sum_{i=1}^2(\delta C_{*,i})\,\partial_{C_i}b .
\end{equation}
Here the commuting derivatives at the middle cut act on $L$ as in
Section~\ref{sec:fields}. The prescriptions agree on $K$. A
transcendence basis of $G/K$ followed by one of $L/G$ is independent
over $T$, by the independent placement of $G$ and the regular free
adjunction of $B$. Assign \eqref{eq:tangentder} to this basis over $T$,
then extend the derivation uniquely to $TL$ by separability. For every
remaining element of $L$, differentiating its minimal equation over
the basis and $K$ gives \eqref{eq:tangentder}, since the derivative
in the algebraic unknown is nonzero. This works on the chosen algebraic
component even if the minimal equation factors over the larger field.

\paragraph{2. Translation of the angle coefficients.}
Put $\mathcal T_s=\exp(s\delta)\colon F^0\to F^0[[s]]$.
At fixed generic position the middle center is
$C(0,\nu)=P+\nu t+\sqrt{1-\nu^2}\,n$ with square root of constant term
one. Expand an entry $b$ of the field generated by $L$ and the first
$M$ incidence in $\nu$ there. Then
\begin{equation}\label{eq:angletranslate}
 b(0,\nu)=\sum_{j\ge j_0}b_j\nu^j,\quad b_j\in F^0,
 \qquad b(s,\nu)=\sum_{j\ge j_0}\mathcal T_s(b_j)\nu^j .
\end{equation}
For the middle jets, frame and centers this is ordinary graph
translation. For $b\in L$ write $\Theta_\Delta b$ for its Taylor
series in the commuting center derivatives with increment $\Delta$.
Equation \eqref{eq:tangentder} and the chain rule give
$\mathcal T_s(b)=\Theta_{C(s,0)-C_*}b$ by recursion in $s$.
The same formula holds for every center derivative of $b$. Thus
translating the coefficients of $\Theta_{C(0,\nu)-C_*}b$ first moves
the offset to $C(s,0)$ and then adds $C(s,\nu)-C(s,0)$. The two
Taylor maps compose to $\Theta_{C(s,\nu)-C_*}$ by the binomial formula.

This proves \eqref{eq:angletranslate} first for polynomial expressions
in the generators. If such an expression vanished identically at
$s=0$ as a series in $\nu$, every translated coefficient would vanish
as well, contrary to the embedding of Section~\ref{sec:spec} for a
nonzero element. For a nonzero leading coefficient $b_{j_0}$, the series
$\mathcal T_s(b_{j_0})$ is a unit with constant term $b_{j_0}$.
Consequently \eqref{eq:angletranslate} respects products and inversion
by Laurent division. Sums are coefficientwise, with cancellations
preserved since $\mathcal T_s$ is injective. In particular the expansion
of the free incidence is still faithful at $s=0$, and its leading
$\nu$-order is unchanged. For entries regular in $\nu$, reduction
modulo $\nu$ therefore commutes with setting $s=0$. Differentiation in
$\nu$ is termwise, and $\partial_s\mathcal T_s(b_j)=\mathcal T_s(\delta b_j)$.
By \eqref{eq:depend} all entries of $A$ are
rational expressions in this field, so no fractional powers enter.
For a moving limiting coordinate $\mathcal T_s(X_0)$ we have
$\delta X_0\ne0$ in $F^0$. Thus the limiting jets in \eqref{eq:restore}
at $s=0$ are obtained in $F^0$ by iterating
$(\delta X_0)^{-1}\delta$ on $Y_0$.

\paragraph{3. The second middle mark.}
Let $x_s$ denote the translated first graph coordinate of $M$. Divide
the incidence equation $F(x_s+\eta,C(s,\nu))=0$ of
Section~\ref{sec:spec} by its known factor $\eta$. At $\eta=\nu=0$
the quotient vanishes and its $\eta$-derivative is $F_{xx}/2\ne0$.
All its coefficients in $\eta,\nu$ belong to the field
$\mathcal T_s(T)$. Successive implicit solution therefore gives the
second near root in $\mathcal T_s(T)[[\nu]]$. Taylor substitution
gives the same assertion for every finite list of jets at this root.
The first mark and common center already have this property.
Laurent division now places the coefficients of every rational
function of the two marks in $\mathcal T_s(T)$. In particular a
nonzero polynomial relation over the two marks, after clearing
denominators and collecting distinct monomials, has a first nonzero
row of angle coefficients over this very field. A further algebraic
choice of frame only requires a finite algebraic extension.

\subsection{Transversality and freeness of the limiting end}

If the limiting incidence of $A$ were tangent, its position would be
one of the two unit normal translates of the offset of $M$. In particular
its whole graph would be determined by the middle data. The near
solutions would have coefficients algebraic over these data, by the
ordinary fold argument (the limiting graph and its offset both move).
The relative basis of $\jfield_B$ in $F^0/E^0$ remains independent
over all such expansions by lowest order in the angle and then in the
position increment. This contradicts \eqref{eq:depend}, since the
basis is nonempty and recoverable from $E,\jfield_A$. Thus the limiting
mark of $A$ is transverse.

In particular it is a \emph{free} transverse mark over $E^0$. Here
are details of this last step. By \eqref{eq:angletranslate} we may now
set $s=0$ and expand only in $\nu$. Write
$\jfield_A^0$ for the limiting position and jets. All coefficients
of the mark of $A$ lie in $E^0(\jfield_A^0)$ by transverse implicit
solution and graph translation. The reverse rational expression for
$B$ in \eqref{eq:depend} recovers all its residue jets by taking
constant terms of quotients, even if a denominator has positive order.
Indeed each nonzero denominator retains its first nonzero coefficient
at $s=0$, so the division takes place over $E^0(\jfield_A^0)$.
Consequently $E^0(\jfield_A^0)=F^0$. Polynomial identities of the
$A$ incidence specialize in a regular graph chart. The algebra
generated by its coordinates and jets over the center field stays
a domain after base change to $E^0$ by regularity. Its dimension
in transcendence degree is $h-1$, already attained in the image.
A nonzero kernel would lower this number by the dimension test in
Section~\ref{sec:spec}, using a finite list lifting a transcendence
basis together with a proposed kernel element. This proves freeness.

Switch the two near $M$ marks on $C$. This is a regular change on
the cover, fixing the divisor $\nu=0$ pointwise and leaving all
Taylor-translated $G,B$ data unchanged. It replaces $A$ by $A'$
in its rational expression. Both resulting points lie on the same
recentered $A$ graph. Indeed \eqref{eq:restore} identifies the graph in
the transverse expansion, and \eqref{eq:angletranslate} translates
each initial jet along that graph. The root exchange is a substitution
in the two-variable series for the regular position and jets.
Thus the rational expression for $A'$ in terms of $A,H,H',G$ from
\eqref{eq:switched} agrees, as a Laurent series along the middle fold,
with the near solution on this given graph. Its coefficients are
identities over the free transverse $A$ incidence just established.
This conclusion is at a generic point of the divisor. A further
specialization to a double tangency requires care with denominators.

\subsection{Independent tangent directions are impossible}

Choose ordinary tangent data of $A$ and $M$ over the same generic center,
with independent relative transcendence bases and any conjugate choices
of the algebraic entries. Each of the two choices of normal on either
graph is allowed, since both offset centers are generic. Suppose their
offset tangents are distinct. Let $D_A,D_M$ be their smooth fold
equations in the incoming plane $C_-$. They form coordinates by
independence of their differentials. On the joint cover put
\[
 D_A(C_-)=a^2,\qquad D_M(C_-)=r^2.
\]
With algebraically closed coefficients $k$ containing the chosen data,
the formal ring is $R=k[[a,r]]$. Apply $T$ twice on the $M$ cover to
obtain $C,C_+$ and the two middle marks. Taylor translate $G$ in $C$.
We claim that the switched mark is meromorphic in $R$ and that
\begin{equation}\label{eq:joint}
                  D_A(C_+)\ \text{is a square in }\Frac R .
\end{equation}

To prove the claim take instead the graph increment $s$ and angle $\nu$
on the marked middle circle. They are coordinates on the $M$ cover
because reflection at the marked point is a regular involution there.
Write $D(s,\nu)=D_A(C_-(s,\nu))$. Then
\[
 R=k[[s,\nu]][a]/(a^2-D(s,\nu)),\qquad
 k_1=\Frac(R/(\nu)).
\]
Here $D(s,0)$ has a simple zero in $s$ by the assumed distinct directions.
The map to $k_1[[\nu]]$ fixing $s$ and lifting the selected residue root
of $a^2=D$ is injective. Indeed the root is simple over $k_1$ and
$1,a$ are independent modulo $\nu$ over $k((s))$. Compare the least
$\nu$-order in the two-term representation to prove injectivity.

On $\nu=0$ the parameter $a$ restores a transverse $A$ mark at the
generic point. Explicitly, for finite individual truncations of
dimensions $h_A,h_M$ including the first jets, and background dimension
$g$ including the center, the joint tangent data have dimension
$h_A+h_M+g-4$. The transverse angle of $A$ is a unit times $a$.
The original independent residue values at $a=0$ and this positive-order
angle give one more dimension. This is exactly the dimension of the free
$A$ incidence over the $M$ tangent data with $G$. The argument allows
any selected algebraic sheet of the latter data, chosen identically
in the preceding specialization. Hence the residues of relative bases
of $G$ and of the transverse $A$ incidence are jointly independent over
the translated $M$ tangent field $\mathcal T_s(T_0)\subset k_1$.
Choose lifts of these basis entries regular in $\nu$, and denote the
tuple by $Z$. If a finite relation $\sum_I b_I Z^I=0$ held over the
two near $M$ marks in $k_1((\nu))$, clear denominators and take
$m=\min_{b_I\ne0}\operatorname{ord}_\nu b_I$. By Step~3 of
Section~\ref{sec:translate} the coefficients $[\nu^m]b_I$ lie in
$\mathcal T_s(T_0)$, up to a finite algebraic extension, and at least
one is nonzero. Reducing after division by $\nu^m$ would give a
nontrivial polynomial relation among the residues of $Z$ over that
field, contrary to their independence. The two marks themselves have
the independent product dimension by Taylor translation as proved in
Section~\ref{sec:spec}. This verifies
the full generic product for the initial data of \eqref{eq:switched}.
Equivalently one may first use the free second $M$ incidence over the
first with $G$, then the free $A$ incidence. Regularity ensures a domain
at these steps. Thus no nonzero denominator in the switched formula
vanishes identically in $R$.

It remains to check that specializing the Laurent coefficients gives
the same branch as lifting the transverse root. On $\nu=0$ the
embedding of $E^0(\jfield_A^0)$ into $k_1$ just obtained takes the
derivation $\delta$ to $\dd/\dd s$. For the middle jets this is Taylor
translation, and for $G$ it is the chain rule in \eqref{eq:tangentder}.
For the limiting $A$ mark differentiate its incidence equation and the
graph jets. The graph-coordinate derivative is determined uniquely
because $a$ is nonzero in $k_1$, so the incidence is transverse there.
The jet derivatives then follow by the chain rule. Thus the embedding
commutes with the recentering in \eqref{eq:restore}. It preserves
the first nonzero coefficient of each denominator, so Laurent division
and the recursive transverse solution commute with it as well.

One need not substitute a possible pole into the power
series of the $A$ graph. The two near graph coordinates above a center
are formal series in its two fold coordinates with the second coordinate
replaced by its square root. Their sum and product are even in that root,
and their difference is the root times a unit. They give a monic
quadratic with discriminant $D_A$ times a square unit. On $C_+$ the
switched graph coordinate satisfies this quadratic over $k_1((\nu))$,
since its residue is the selected simple root there, and the transverse
Taylor solution just identified is its unique lift. The coefficients
of the quadratic already lie in $R$ by substitution
of the center increments. Since the coordinate is meromorphic in $R$,
injectivity gives the polynomial identity in $\Frac R$.
This proves \eqref{eq:joint}.

But \eqref{eq:unip} gives a nonzero linear coefficient in $r$ in
$D_A(C_+)$ because the projected first displacement of $T^2$ is a nonzero
multiple of the $M$ offset tangent, which $\dd D_A$ does not annihilate.
The initial $D_A(C_-)=a^2$ has no linear part. A series of total order
one cannot be a square in the fraction field, since total orders
subtract under division. Equivalently the two conormals would have to
pair to zero under the inverse area form, forcing them to be proportional
in dimension two. This contradiction proves the assertion.

\subsection{The common direction and the two-offset obstruction}

If no independent pair can be selected, every choice over the generic
center has one common tangent direction $\Xi$. Indeed any nonconstant
relative parameter could be varied independently, and all algebraic
conjugates can be paired with a fixed choice on the opposite side.
In characteristic zero a quantity fixed under all these choices lies in
the base field. Thus in complex coordinates
$\Xi=\dd w/\dd\bar w\in\C(w,\bar w)^*$, and reality gives
$\Xi\Xi^*=1$. In particular, on \emph{both} offsets of $M$,
\begin{equation}\label{eq:offsetfield}
              \Xi(P+n)=\Xi(P-n)=\tau(P).
\end{equation}
The same holds for $A$. The two evaluations on $M$ alone suffice.

\begin{lemma}\label{lem:direction}
A real rational direction field cannot satisfy \eqref{eq:offsetfield}
on a nonalgebraic real formal graph.
\end{lemma}
\begin{proof}
Write a unit normal in complex coordinates as $(v,1/v)$. At a generic
center $X=(w,\bar w)$ on one offset we have
\[
 v^2=-\Xi(X),\qquad \Xi(X+2(v,1/v))=\Xi(X)
\]
by choosing the normal toward the opposite offset. If $v$ is quadratic
over $\C(X)$, both signs satisfy the identity. It can be iterated with
the same $v$ at every step. Indeed the transformation
$(X,v)\mapsto(X+2(v,1/v),v)$ on the irreducible normal cover has
two-dimensional image by its explicit inverse on the image. Thus it is
dominant. If $v$ is rational the same iteration works when its value
is unchanged at the translated center, again by the inverse. Infinitely
many steps force $\Xi$ to be constant along the whole normal line by
rationality.

These normal lines are then parallel or concurrent. In fact write the
direction as a pair of relatively prime polynomials. Distinct lines of
different directions can meet only in their finite common zero set.
Fixing one general line, its intersections with the varying nonparallel
lines must be one fixed point by irreducibility of the family. This
argument can be performed over the field of that first general line.
The point is fixed over the original constants too, since it belongs
to the finite base locus. Parallel normals give a line by differentiation,
and concurrent normals give constant squared distance to the common
point. Both contradict nonalgebraicity.

There remains a possible sign reversal of a \emph{rational} normal.
Write $v=A/B_0$ in lowest terms. It is a unit real normal, in the
sense $v v^*=1$, since the other possible constant sign is excluded by
evaluation at a regular real point, where the product is positive.
Thus $A,B_0$ have equal total degree $d$ by unique factorization.
A constant cannot reverse sign. For a free variable $t$ the polynomial
$A-tB_0$ is irreducible over $\C(t)$ by coprimality and linearity in
$t$. The sign reversal implies
\begin{equation}\label{eq:reverse}
 A(w+2t,\bar w+2/t)+t B_0(w+2t,\bar w+2/t)
       =b(t)(A-tB_0)(w,\bar w).
\end{equation}
Indeed the left side vanishes on the generic fiber $v=t$ and has
the same degree. The top forms must be proportional, say
$A_d=c B_d$ with $c\ne0$, and $b(t)=(c+t)/(c-t)$.
The terms of degree $d-1$, after multiplying by $(c-t)/2$, give
\begin{equation}\label{eq:extreme}
 (c^2-t^2)(t\partial_w+t^{-1}\partial_{\bar w})B_d
      =t(A_{d-1}-c B_{d-1}).
\end{equation}
The coefficients at $t^3$ and $t^{-1}$ force both derivatives of
$B_d$ to vanish, impossible for $d>0$. This exhausts the alternatives.
\end{proof}

Lemma~\ref{lem:direction} contradicts \eqref{eq:offsetfield} and
completes the finite-dimensional case. Together with
Lemmas~\ref{lem:conormal} and~\ref{lem:isometry} this rules out
\eqref{eq:depend} under all the switching hypotheses.
Appendix~\ref{app:direction} examines the stronger single-reflection
identity separately.

\section{Descent of square classes}\label{sec:descent}

Before the length induction we give the three field arguments it uses.
The first treats a free mark. The next two explain why a sign survives
passage through a tower of other choices, and where the four-sheet
test enters.

\begin{lemma}[Free descent]\label{lem:freedescent}
If $H/K$ is regular and $EH=\Frac(E\otimes_K H)$, and classes of
$a\in H^*$ and $b\in E^*$ agree in $EH$, they are restrictions of one
class of $K$.
\end{lemma}
\begin{proof}
Over an algebraic closure of $E$, $a$ is square. It is already square
over $H\overline K$, since otherwise the quadratic field obtained there
would remain a domain on further extension of the algebraically closed
constants. A chosen root transforms by a sign under the Galois group
of $\overline K/K$. This sign cuts out a trivial or quadratic field,
say $K(\sqrt c)$ (subtract the conjugate of a generator to get a
trace-zero generator). Dividing the chosen root by $\sqrt c$ gives
an invariant in $H$. This uses only finite Galois descent on the
coefficients, valid by regularity. Hence $[a]=[c]$ in $H$ and $[b]=[c]$
in $E$, since $EH/E$ is regular.
\end{proof}

\begin{lemma}[One sheet and a tower]\label{lem:tower}
Let $N/K$ be the splitting field of a natural $S_m$ choice,
$m\ge3$, with sheet $P$. Let $E/K$ be a finite sequence of adjunctions,
disjoint from $N$, such that after base change by $N$ each step is
regular, quadratic, or one sheet of a natural symmetric group of degree
at least three. If $[a(P)]=[b]$ over $E(P)$, with
$a(P)\in K(P)^*$ and $b\in E^*$, both classes descend to one class of $K$.
\end{lemma}
\begin{proof}
Choose $w_1^2=a(P)b$ in $E(P)$. Its conjugates $w_i$ indexed by the
sheets satisfy $w_i^2=a_i b$ equivariantly. The classes of $a_i/a_j$
in $N$ lie in the kernel to $NE$. Filter this kernel by the successive
fields. A regular step kills nothing, and neither does a symmetric
sheet of degree at least three, since the only index-two subgroup of $S_m$
is the alternating group, whereas a point stabilizer contains an odd
permutation. Each quadratic step kills at most one dimension over
$\F_2$, by writing a possible square root as $x+y\sqrt d$.
These successive kernel quotients are stable under $S_m$ acting
trivially on $E$, and each nonzero one is a trivial module.
But the span of the ratios has no nonzero trivial quotient. All the
generators are conjugate and the three on a triangle sum to zero.
Intersecting with the filtration shows that the span is zero.
Thus $w_i/w_j\in N$.

For a separating coordinate $x_i$ of the sheets choose $l$ such that
$v=\sum_i x_i^l w_i\ne0$, possible by the Vandermonde determinant.
Then $v\in E$ and $w_1/v\in N$ is fixed by the first stabilizer, so
lies in $K(P)$. The common class is represented by
$v^2/b=a(P)/(w_1/v)^2\in E\cap K(P)=K$.
\end{proof}

\begin{lemma}[Two marked sheets]\label{lem:pair}
On two distinct sheets $P,Q$ of an algebraic mirror $M$ of degree
$e\ge4$ over $K=K_C$, suppose
$[a(P)]=[b(Q)]$ in $K(P,Q)$. Assume at least one single-sheet function
has even valuation along an ordinary tangent section giving a simple
fold. Then either both classes descend to $K$, or $e=4$ and,
on a single sheet and on the pair respectively,
\begin{equation}\label{eq:pair}
 [b(P)]=\delta_M(C)+[a(P)],\qquad
 \delta_M(C)+[a(P)]+[a(Q)]=0 .
\end{equation}
\end{lemma}
\begin{proof}
In the splitting field choose equivariant $w_{ij}$ with
$w_{ij}^2=a_i b_j$ for $i\ne j$, by transporting a root in the
ordered-pair field. The ratios $r_{ij}=w_{ij}/w_{ji}$ have inverse
under reversal and their products on triangles are signs, independent
of the ordered triple by symmetry. Multiplying all ratios by that
sign makes the products one. With $r_{ii}=1$ this yields
$r_{ij}=c_i/c_j$ equivariantly by taking $c_i=\sum_j r_{ij} x_j^l$
for a common exponent making one, hence every, sum nonzero.
Thus $a_i/b_i=Hc_i^2$ with $H\in K^*$.
Dividing the corresponding roots by $c_i$ gives equivariant
$u_{ij}^2=H b_i b_j$. The square of
$u_{ij}u_{jk}u_{ki}/(H b_i b_j b_k)$ is $H$. Hence $[H]$ is zero
or the discriminant, by the unique quadratic character. In the latter
case a transposition outside the triple would fix this root, impossible
if $e\ge5$. For $e=4$ the two equations in \eqref{eq:pair} follow.

If $H$ is square in $K$, divide it out to obtain
$u_{ij}^2=b_i b_j$. Both single-sheet orders at the chosen fold are
even since their classes agree on a single sheet. At the pair of
coalescing roots the exchange acts by $r\mapsto-r$ in
\eqref{eq:fold}, fixing the residue. The order of $u_{ij}$ there is
the even order of $b_i$, since the orders of $b_i,b_j$ agree.
Thus the constant sign $u_{ji}/u_{ij}$ is positive. The ratios
$u_{ij}/b_j$ now have inverse under reversal and triangle products
equal to a constant sign. The preceding sum construction gives
$b_i/b_j=c_i^2/c_j^2$ with new equivariant $c_i$, proving descent.
\end{proof}

A plane function of either incident center has the required even order because
the center map on the marked space has ramification index two along
the tangent section, and reflection at the mark preserves that section.
We use a visible ordinary section from Proposition~\ref{prop:group}.

\section{Joint induction and closing the word}\label{sec:induction}

Call a line or circle \emph{available} at the front of $W$ if it occurs
in the initial block in its pencil. Let $V(W)$ be the span of the signs
of these available labels at the initial center, zero if there is no
such block. A repeated higher-degree label is available only if it is
the very next letter. Two occurrences of an equal label cannot be
interchanged. We prove the following assertions for all reduced words
in both directions.

\begin{enumerate}
\item[(I)] A nonalgebraic first mark is free over the rest.
An algebraic first mark has group $S_e$ over the rest, except that
a first higher-degree mark immediately followed by the same label
has residual group $S_{e-1}$ on the other roots. The step adjoins
one sheet of the indicated choice.
\item[(II)] For algebraic ends $A,D$ of $A I D$ their splitting
fields over $E_I$, using the residual choices if applicable, are
linearly disjoint unless the labels coincide and the intervening
letters can all be interchanged with that label.
\item[(III)] The kernel of the initial plane square classes in
$E_W$ is $V(W)$.
\end{enumerate}

For the empty word the kernel is zero. For one letter (I) follows by
Lemma~\ref{lem:free} and Proposition~\ref{prop:group}, and (III) follows
from regularity or the point stabilizer argument in
Lemma~\ref{lem:tower}. At length $n\ge2$ we first prove (I) for
nonalgebraic ends, then (II), then the algebraic part of (I), and
finally (III). We give the details of the field comparisons in this
order.

The reason for keeping (III) in this induction is already visible
with three letters. If the middle choice is quadratic, two different
end signs might agree after adjoining its square root. Taking the norm
only puts a class in the kernel for the remaining interval. Assertion
(III) describes that kernel before the next comparison is made.

\subsection{The free ends}
Suppose a nonalgebraic end fails to be free. If the other end were
algebraic, deleting it would preserve algebraicity of the dependent
position by transitivity, since its adjunction to the middle is finite.
This contradicts shorter (I). Both ends $A,B$ are therefore
nonalgebraic and each is separately free over the middle by shorter
(I). Corollary~\ref{cor:equal} gives \eqref{eq:depend}. An empty
middle is impossible by Lemma~\ref{lem:compare}, since coincident
marks cancel.

Write the middle as $M U$. If $M$ is nonalgebraic, shorter (I)
on $M U B$ gives exactly the free choice over $G(\jfield_B)$.
If algebraic, (I) on $M U$ gives at least two choices, even after
removing a known root in degree at least four. They persist after
the free extension at $B$ over $G$. All switching hypotheses are
thus satisfied. Sections~\ref{sec:switch} and \ref{sec:two} give a
contradiction. This establishes free adjunction at length $n$.

\subsection{A comparison through a higher-degree first mark}
We isolate the argument used twice below. In an interval $M U$ on which
(I) and (II) are already known for all subintervals, let $M$ have
$e\ge4$ and denote the cuts before and after it by $C_0,C_1$.
Suppose
\begin{equation}\label{eq:pass}
                    [f(C_0)]=[b]\quad\text{in } E_{M U},
                   \qquad b\in E_U^* .
\end{equation}
If the next mark is on the same $M$, we require also that $b$ be in
the field after removing that next mark. This holds for a function of
the final center or for $b=1$. We show that the input class is zero.

Here are the tower hypotheses for the use of Lemma~\ref{lem:tower}.
If $U$ does not start with $M$, retain the full splitting field at
$C_1$ and build $E_U$ from left to right. At each new algebraic end
its splitting field over the interval already built is disjoint from
the retained one by (II) on the interval including the two ends.
The exception cannot occur, as no intervening letter interchanges
with $M$. At a free end regularity persists under base change.
Thus the retained group stays full and all added steps have unchanged
groups. If the first mark of $U$ is $Q$ on $M$, begin instead over
$K_{C_1}(Q)$ with the residual group. The intervening $Q$ prevents
the exception at every later step. This proves the same tower
assertions there, including disjointness by successive preservation
of the retained degree.

Without a repetition, Lemma~\ref{lem:tower} makes $[f(C_0)]$ a class
of $C_1$ on the first incidence, so it is zero by
Lemma~\ref{lem:plane}. With a repetition call the first mark $P$,
the next $Q$, and the cut after $Q$ $C_2$. Apply the tower lemma over
$K_{C_1}(Q)$ with $m=e-1\ge3$. It yields $[b_1(Q)]$ agreeing with
$[f(R_PC_1)]$ in the ordered-pair field and with $[b]$ over $E_U$.
Ordinary descent in Lemma~\ref{lem:pair} again finishes the proof.
Its alternative requires $e=4$ and
\[
              [b_1(Q)]=\delta_M(C_1)+[f(C_2)].
\]
Over $E_U$ this says $\delta_M(C_1)$ equals $[b]+[f(C_2)]$
from the suffix after $Q$. Apply the same tower comparison at $Q$.
Ordinary descent is impossible by Lemma~\ref{lem:plane} for the
nonzero sign $\delta_M$. If a further equal mark is present, the
ordered-pair exception would require
\[
 \delta_M(C_2)+\delta_M(R_QC_2)+\delta_M(R_{Q'}C_2)=0
\]
for distinct marks $Q,Q'$ over $C_2$, contrary to \eqref{eq:sign}.
This last application uses only that the right side comes from the
suffix after $Q$, since no third comparison is needed. Thus
\eqref{eq:pass} always forces a zero input class under the stated
hypotheses.

\subsection{Opposite algebraic ends}
By shorter (I) each individual end has full indicated symmetric group
over the middle. Nontrivial intersection of the two splitting fields
would give a common nontrivial Galois quotient, hence a common
quadratic character. To see the group assertion directly, in any
symmetric group a normal subgroup containing an odd permutation is
the full group. If a permutation has a cycle of length at least three,
its commutator with a transposition on two consecutive letters in the
cycle gives a three-cycle. A product of disjoint transpositions with
a fixed point gives the same conclusion by using that point. For a
fixed-point-free product of an odd number of transpositions, either
there is just one or there are at least three. In the latter case the
commutator with a transposition joining two pairs gives a double
transposition with a fixed point, reducing to the preceding case.
All three-cycles generate the alternating group by pairing
transpositions. This proves the assertion, including the small groups.
The residual discriminant is the original sign because deleting a
known root removes a square. Equality of the two signs would give
\[
          \delta_A(C_{\rm in})=\delta_D(C_{\rm out})
                          \quad\text{in }\scl(E_I).
\]

Pass from left to right through $I$. The current left class $f$ is
either the original higher-degree sign alone, or a sum of distinct
signs of one pencil including the original $A$. It is nonzero by the
individual sign results. A first nonalgebraic step is impossible by
free descent and Lemma~\ref{lem:plane}. A first higher-degree step is
impossible by \eqref{eq:pass} inside the shorter middle.
For a first power $L^n$ write the remaining middle as $U$. Taking
the norm over $E_U$ makes the right side square, since the power
is a full quadratic choice by shorter (I). Its plane norm is therefore
killed in $E_U$, so belongs to $V(U)$ by shorter (III).
Lemma~\ref{lem:norm} implies the support restriction. By the visible
noncircular offset or the extreme component of a pencil,
$f$ must be a sum in the pencil of $L$. It is unchanged at the next
cut by the explicit shifts. Removing the quadratic extension from
the equality adds at most $\delta_L$ at this new cut.
Consequently the new sum still contains $A$, since encountering $A$ itself
after only members of its pencil would have permitted a combination
in the original word, contrary to reduction. This proves the induction
through the middle.

At the final cut equality of plane signs, by their separation and
pencil independence, forces $A=D$ and all intervening letters
interchangeable with it. This includes the empty interval. We have
proved (II). To finish (I) for algebraic first letters, base change
their splitting field over the middle by the last choice. A free last
letter gives a regular extension by shorter (I). An algebraic last
letter gives disjointness by (II), except for the indicated equal ends.
For a power that exception contradicts reduction. For higher degree
it means adjacent equal labels, and fixing the other mark leaves exactly
the natural point stabilizer $S_{e-1}$ on the remaining roots.
They are distinct marks by reduction. This proves (I).

\subsection{The kernel on the initial plane}
A first nonalgebraic mark gives zero kernel by free descent with $b=1$
and Lemma~\ref{lem:plane}. A first higher-degree mark gives zero
kernel by \eqref{eq:pass}, now using (I) and (II) through the present
length. For a first power $D^n$ let $H/K_1$ be its quadratic field at
the second cut and $E=E_U$ the rest. By (I), $H$ and $E$ are disjoint
over $K_1$. Suppose $a$ on the input plane is square in $HE$.
Its norm belongs to $V(U)$ by shorter (III), so its norm class is
zero by Lemma~\ref{lem:norm}. Write $\sigma$ for the nontrivial
involution fixing $E$ and $w^2=a$ in $HE$. Then
$\sigma w/w\in H$ since its square $\sigma a/a$ is square in $H$.
Choose $v\in H$ with $s=vw+\sigma(vw)\ne0$, using $1$ or a nonzero
anti-invariant. Now $s\in E$, $s/w\in H$ and $s^2\in E\cap H=K_1$.
Thus $[a]$ agrees on $H$ with a class $\beta=[s^2]\in V(U)$.
Taking the norm in the opposite direction makes the norm of $\beta$
zero. If nonzero, $\beta$ belongs to the pencil of $D$ by
Lemma~\ref{lem:norm} and the extreme component argument.
All its labels are therefore available at the front of the whole
word. Transport these unchanged to the input cut. The only further
class killed on the single quadratic field is $\delta_D$.
This proves containment in $V(W)$, and each generator is killed by
bringing its letter first. The joint induction is complete.

\subsection{The closing contradiction}
If a nonempty reduced word acted identically, both centers bounding
its first letter would belong to the suffix field. For a line or circle
this contradicts the full quadratic choice in (I), since the conjugate powers
are inverses and never agree identically, by the nonzero shift or
nonconstant multiplier. For any other first mark the two centers are
distinct by transversality. Their two unit circles have at most two
common positions, by subtracting their equations and intersecting a
line with a circle. Hence the position has degree at most two over
the suffix field. This contradicts either free adjunction or the degree
$e$ or $e-1$, at least three. Conversely all reductions preserve the
map by \eqref{eq:mirror} and the explicit shifts. This proves
Theorem~\ref{th:words}.

\section{From formal words to colliding trajectories}\label{sec:sharp}

We first prove the pointwise assertions of Theorem~\ref{th:period}.
We will frequently use one description of reduction for standard
supports. A block of a single pencil is \emph{balanced} if each support
occurs equally often with its two signs. A word of signed lines and
circles reduces precisely when it can be emptied by repeatedly deleting
a nonempty contiguous balanced block in one pencil. Indeed a balanced
block can be sorted and cancelled. Conversely, record each maximal
block by its vector of exponent sums. Until a block disappears, swaps
and cancellations preserve its vector and cannot carry a letter across
a different pencil. The first disappearing block therefore had zero
vector. Delete it at once and repeat, merging newly adjacent blocks in
the same pencil. Equivalently, one can sum the vectors from left to
right, merging like neighboring pencils and erasing zero vectors. The
result is unchanged by either elementary operation.

At a regular periodic state the successive intersections are uniquely
defined in their graph charts by transversality. The interiors of
the flights stay away from the boundary outside short endpoint
intervals. Hence the physical map on a neighborhood is the local
composition just studied, conjugated by the incoming center chart at
the initial point. Conjugation by a smooth local diffeomorphism preserves
the first nonzero degree of a return difference, by substitution and
invertibility of the linear part.

\subsection{Which cancellations are physical?}
Use $C_{i-1},C_i$ for the centers before and after the impact at $P_i$.
The vector
\begin{equation}\label{eq:solid}
 N_i=J_0(C_i-C_{i-1})=v_{{\rm in},i}-v_{{\rm out},i}
\end{equation}
is a positive multiple of the normal toward the solid. At a regular
point the solid side is unique. In particular the incoming velocity
has positive scalar product with $N_i$, the outgoing velocity negative.

Suppose that in a reduction two reflections cancel at an unchanged
common cut, so the two center pairs are reversals of one another.
The positions must coincide as series. Indeed, the two possible
positions lie on the perpendicular bisector of the two centers,
and the normal lines at both positions are this bisector by
\eqref{eq:mirror}. If the positions are distinct, differentiating their
squared distance gives zero since both differentials are tangent to
the mirrors. But for two distinct intersections of the two unit circles
their squared distance is $4-|C_i-C_{i-1}|^2$, which varies with the
incidence angle at a fixed first mark. This is impossible. The
coincident position would have opposite solid normals by
\eqref{eq:solid}, again impossible. Equivalently the second incoming
velocity would be the first outgoing velocity at the very same point.

For a cancellation involving a mirror other than a line or circle,
neither of its two letters can have moved by interchange. The intervening
subword must already act identically, so the original two center pairs
are indeed reversed. This excludes every such cancellation. For powers
that do interchange we keep track of the original signs. Parallel-line
translations retain $v$, and concentric rotations retain $d$, so the
sign of each letter records exactly the physical side of its original
impact. Vanishing of the word implies zero exponent sum on every
support. Thus the length in individual reflections is even. At length
two there could have been no intervening interchange of distinct
supports, and the unchanged-cut argument excludes it.

This proves the formal obstruction. Conversely, for a given physical
periodic state whose formal supports are all lines or circles, reduction
of its signed word suffices for flatness by Theorem~\ref{th:words}.
Balance alone need not specify the order of the letters. If the return
is identical on an open set, the graph coordinate of each mark ranges
over an interval by submersivity. At every point in that interval the
arclength derivative of curvature vanishes by the formal obstruction.
Thus curvature is constant there, giving an actual line segment or
circular arc.

\subsection{Convexity and analyticity}
For a convex table every tangent line supports the entire table.
The solid normals on a common line must agree, since a fixed interior
point lies strictly on the inward side. At a smooth convex point
$N\cdot P''\le0$ for a parametrization of the boundary, by the local
maximum of its projection on the fixed solid normal. Opposite-sided
circle jets would have opposite nonzero signs of this expression in
regular parameters. Thus convexity excludes every flat return, using
only the smooth pieces at the hits.

For a compact analytic boundary, each connected component containing
a line or circle jet lies entirely on that support. Indeed the equation
of the support vanishes to infinite order in a convergent chart and
then on successive overlapping charts by the one-variable identity
principle. A compact embedded component has no endpoints, hence is
open and closed in the support. It cannot be a line, and on a full
circle the continuous choice of solid normal has constant radial sign.
No opposite pair exists even if the table has holes. This proves
pointwise finite order in all the cases of Theorem~\ref{th:period}.

\subsection{Why the two regularity qualifications are necessary}
In the first construction use a flat face with coordinates centered at
its reference hit. Replace $h=0$ on a small subinterval by
\[
 h=\eta\,\chi_0(s)e^{-1/s^2}\quad(s\ne0),\qquad h(0)=0 ,
\]
where $\chi_0$ is smooth, supported inside the face, and one near zero.
For small $\eta>0$ the island shrinks, all reference arcs still have
their first hits, and every derivative at the hit is unchanged. Thus the
return remains flat. No segment of the tangent line through that point
remains, and its zero curvature excludes any circular arc there.

For the analytic assertion keep the reference positions and the
disjoint small neighborhoods of the parallel construction. Use Cartesian
coordinates $s,h$ tangent to the line and pointing into the solid,
respectively. Replace \emph{each} island by the closed analytic oval
\begin{equation}\label{eq:oval}
                 (s/\rho)^{2m}+((h-\rho)/\rho)^2\le1 ,
                 \qquad m\ge2 .
\end{equation}
Its defining gradient never vanishes on its boundary. It lies in
$|s|\le\rho$, $0\le h\le2\rho$ and touches the support at the origin,
so the same transverse reference orbit is realized for small $\rho$.
The lower graph is
$\rho(1-\sqrt{1-(s/\rho)^{2m}})=O(s^{2m})$.
The impact positions agree with the flat model through degree $2m-1$
in the input increments by the implicit equation, and reflection uses
one derivative of the graph. Thus each center map agrees through
degree $2m-2$. Composition preserves that agreement. The resulting
analytic table has return order at least $2m-1$ and finite by the
previous paragraph. This works at every fixed $2k\ge4$ and at any
field by dilation. Section~\ref{sec:spectrum} will prescribe the order
exactly by changing just one of the ovals. In particular analyticity cannot be used as a
finite list of local conditions replacing convexity in a uniform
order test.

\subsection{Size of the periodic sets}
On any chart with finite order at every fixed point of $\B^q$, take
a scalar component $g$ of the difference and a nonzero derivative of
minimal positive order at a fixed point. Removing one differentiation
gives a derivative $h$ which vanishes there and has nonzero gradient.
The regular zero set of each such $h$ is locally a smooth curve by
the implicit function theorem. Taking all components and multi-indices
on a countable atlas covers the fixed points by countably many such
curves. One uses all these level sets because the derivative $h$
chosen at one point need not vanish at every neighboring fixed point.
Countably many charts suffice on each regular level set by second
countability. For $C^N$ return maps and orders at most $N$ the same
argument gives $C^1$ curves.

Adding the time along an open flight gives smooth maps on curve
charts times intervals. They cover the colliding periodic states
in the interior, by selecting the preceding collision. Local compact
exhaustion makes these parametrizations Lipschitz. The Hausdorff
dimension bounds one and two follow by covering parameter boxes by
small cubes, and give nullity for the smooth Liouville measures.
A countable union over periods preserves the bounds when all periods
are covered. Free circles wholly inside a table are absent from this
suspension.

For $q=1$ the regular return set is empty in every table. Indeed
$C'=C$ forces $c=0$ by \eqref{eq:mirror}, which is grazing.
For sharpness at each $q\ge2$ take a disk of scaled radius $0<R<1$.
Centers at distance
$d\in(1-R,1+R)$ that reach the boundary advance by $-2\alpha(d;R)$
at every hit, since every outgoing arc initially enters the disk and
the two circles have just two intersections. As $d$ moves between
the endpoints, $\alpha$ runs from $\pi$ to zero continuously. For
any $q\ge2$ choose $\alpha=\pi-\pi/q$, so the advance is $2\pi/q$
modulo $2\pi$. The circle of centers at that
distance gives a one-dimensional family of primitive period $q$.
Suspending a short positive time interval gives a two-dimensional
family because the velocity angle changes at nonzero speed at fixed
center. Thus the disk attains both bounds for each $q\ge2$.

\section{A terminating order test}\label{sec:uniform}

We prove Theorem~\ref{th:contact} and the uniform assertions of
Theorem~\ref{th:period}. Taking limits of increasingly flat returns
could lose transversality, separation of impacts or even a center
chart. Instead we encode failure of the desired conclusion by finitely
many \emph{strict} tests. We first force reduction of the osculating
word and stationarity of the curvature at every hit. A polynomial
estimate then controls all higher contact orders at once.

\subsection{A test on regular jets}
Fix $q$. For $j\ge3$ take polynomial jets in two variables
$\xi=(\xi_1,\xi_2)$ through total degree $j$ of centers
$C_0,\ldots,C_q$ and positions $P_1,\ldots,P_q$. Put
$N_i=J_0(C_i-C_{i-1})$. Impose
\begin{align}
 |P_i-C_{i-1}|^2=|P_i-C_i|^2&=1,\quad C_q=C_0
                  &&\text{through degree }j,\label{eq:test}\\
 N_i\cdot\partial_lP_i&=0\quad(l=1,2)
                  &&\text{through degree }j-1.\label{eq:tangent}
\end{align}
At zero require
\begin{gather}
 (\det\dd C_0)^2>0,\qquad |N_i|^2>0,\qquad
           \sum_l|\partial_l P_i|^2>0,\label{eq:str}\\
 |P_i-P_h|^2>0\quad\text{or}\quad N_i\cdot N_h>0
                                      \qquad(i<h).\notag
\end{gather}
A regular return identical through degree $j$ provides these jets on
$C^{j+1}$ pieces by Section~\ref{sec:kin}. In particular the solid
side is the same at repeated visits to a point.

For each $i$ choose $l$ with $V=\partial_lP_i(0)\ne0$ and write
$U=\partial_l^2P_i(0)$, $Z=\partial_l^3P_i(0)$. Use the polynomial
in a plane variable $X$
\begin{equation}\label{eq:osc}
 F_i(X)=2|V|^2N_i\cdot(X-P_i)-(N_i\cdot U)|X-P_i|^2
       =a_i|X|^2+2b_i\cdot X+c_i ,
\end{equation}
where the terms on the left use values at zero. Its gradient at $P_i$
points into the solid, and its first two derivatives along the impact
curve vanish there. Thus for actual jets this is the oriented
osculating circle or line. Changing the regular impact parameter multiplies $F_i$ by a positive
scalar, since $N_i$ annihilates the tangent. The coefficient vector
is nonzero, as is
$(a_i,b_i)$. For the same choice of $l$ put
\begin{equation}\label{eq:W}
 W_i=|V|^2\det(V,Z)-3(V\cdot U)\det(V,U).
\end{equation}
This is $|V|^5$ times the derivative of signed curvature with respect
to the chosen parameter, by differentiating $\det(V,U)/|V|^3$.

Two letters belong to one pencil precisely when $(a_i,b_i)$ and
$(a_h,b_h)$ are proportional. This includes two lines. Inverse
letters have negatively proportional \emph{full} coefficient vectors,
and conversely. Proportionality is the vanishing of all two-row minors.
Under proportionality the dot product of the two full vectors cannot
vanish, so failure of negative proportionality is expressed by a
nonzero minor or a positive dot product. Thus failure of reduction is
a finite Boolean combination using only conjunctions and disjunctions
of strict polynomial inequalities. Indeed, list the finitely many ways
to delete balanced blocks, specifying pairings within them as in
Section~\ref{sec:sharp}. Each proposed history must fail at least one
of its pencil or inverse tests. This description avoids division by
curvature at a line.

Complete the test by requiring either failure of reduction or
$\sum_i W_i^2>0$, taking the union over the choices of nonzero $V$.
All tests have rational coefficients. There is no simultaneous
solution by real formal series. To see this, at each hit take a
component of $P_i$ with nonzero differential as one local variable.
By \eqref{eq:tangent} the other component depends only on that
variable, since both derivatives lie in the same one-dimensional
kernel. This reconstructs a formal mirror tangent to $C_i-C_{i-1}$.
The two unit equations give
\[
 (C_{i-1}-P_i)\cdot(C_i-C_{i-1})=-|C_i-C_{i-1}|^2/2 .
\]
Consequently the mark is transverse and \eqref{eq:mirror} holds.
The initial center is a coordinate system, so the return is a formal
identity. The proof in Section~\ref{sec:sharp} excludes a cancellation
at an unchanged cut using just \eqref{eq:str}. Hence all mirrors are
formally lines or circles, with reducible signs, and every $W_i$ is
zero. This contradicts the last test.

\subsection{Real specialization and effective elimination}
We include the real-algebra argument since ordinary finite-dimensional
compactness of the unknown jets is unavailable.

\begin{lemma}\label{lem:signs}
Feasibility of a finite Boolean combination of rational polynomial sign
conditions is decidable over the reals. If realized in an ordered field,
it is realized in the reals.
\end{lemma}
\begin{proof}
Pass to a real closure of the ordered field. We recall the elimination
argument so that the particular transfer used here is explicit.
For one variable $x$ with other parameters fixed, branch first on
the degrees of the polynomials, including identically zero polynomials.
Let $P$ be the square-free part of the product of the nonconstant
ones, obtained by the Euclidean algorithm. The sign patterns are
sampled at the real roots of $P$, at the roots of the square-free
part of $P'$ and at both infinite ends. Indeed signs are constant
between consecutive roots, and $P'$ changes sign between consecutive
simple roots at its endpoint values. Polynomial sign change gives
a root over a real closed field by its linear and definite quadratic
factorization. Constant cases use just the signs of the constants.

For a square-free sampling polynomial $S$ and a test polynomial $g$,
the signature of the symmetric form on the finite algebra $K[x]/(S)$
given by
\[
                 (a,b)\longmapsto\operatorname{Tr}(gab)
\]
is the sum of $\operatorname{sign}g$ over the real roots of $S$.
Indeed the algebra splits into real and conjugate-pair factors.
A real factor contributes the indicated sign and a nonreal factor
contributes zero, since in the basis $1,\im$ its nonzero form has negative
determinant. Compute the matrix by polynomial division and diagonalize
by completing squares, using a sum of two basis vectors if only an
off-diagonal entry is nonzero. Taking $g$ to be every product of test
polynomials with exponents $0,1,2$ determines the counts of all
sign patterns. This is the tensor product of the invertible evaluation
matrix of $1,t,t^2$ at $-1,0,1$, with $t^0=1$ throughout.
Every division and choice of pivot uses only finitely many branches
on signs of coefficients, and rational denominators can be cleared
by positive squares. The resulting Boolean sign test in the remaining
parameters eliminates one existential variable. Iteration proves both
claims, since a final rational sign has the same meaning in all real
closed fields. For transfer from an ordered extension of $\R$ to
$\R$ one can likewise retain any real coefficients as parameters
throughout elimination, since their final sign tests are unchanged.
\end{proof}

\begin{lemma}\label{lem:real}
Let $D_1,D_2$ be commuting derivations on an ordered field $L$ of
characteristic zero. For a finite tuple $f_i$ write
$R=\mathbb Q[D^\alpha f_i:1\le i\le m,\ \alpha\in\mathbb N^2]$,
where $m$ is the tuple length. Given finitely many strictly signed elements of $R$,
there is a homomorphism $R\to\R$ preserving these signs.
\end{lemma}
\begin{proof}
Order the entries $f_{i,\alpha}=D^\alpha f_i$ by
$(|\alpha|,\alpha_1,\alpha_2,i)$ lexicographically. Each has finitely
many predecessors and common derivative shifts preserve the order.
An entry algebraic over its predecessors satisfies a polynomial over
the earlier ring with nonzero derivative $S$ in that entry, by
separability and clearing denominators. Differentiation by any positive
multi-index $\gamma$ gives
\[
 S f_{i,\alpha+\gamma}
   =\text{a polynomial in predecessors of } f_{i,\alpha+\gamma}.
\]
Only placing every derivative on a single occurrence of the indicated
entry reaches that rank. Thus the algebraic indices for each $i$ are
upward closed and have finitely many minimal elements. Indeed any
infinite sequence in $\mathbb N^2$ has an infinite coordinatewise
nondecreasing subsequence by two successive extractions.

Take $b$ large enough to include these minimal equations, their
nonzero derivatives and the sign tests. Invert the product $S_*$ of
those finitely many derivatives. The resulting ring is the polynomial
ring over the localized ring of entries through order $b$ in all the
higher entries transcendental over their predecessors. Generation follows
by the differentiated equations in order, and independence by taking
the last variable in a proposed relation. The localized finite ring
has a finite presentation, since its defining ideal in finitely many variables
is finitely generated. For example take leading monomials in graded
lexicographic order, use the same coordinatewise subsequence argument
for their finitely many minimal exponents, and cancel leading monomials
successively by corresponding polynomials. Include an inverse variable
for $S_*$. This presentation and the required signs have a point in
$L$, hence a real point by Lemma~\ref{lem:signs}. Assign zero to the
remaining polynomial variables and restrict to $R$.
\end{proof}

\subsection{Termination}
If tests of arbitrarily large order were feasible, take solutions of increasing
orders and pad unused coefficients with zeros. Choose a diagonal
subsequence on which the sign of each rational polynomial in finitely
many coefficient slots is eventually constant. There are only countably
many such polynomials, and each sign has three possibilities. Modulo
eventual equality the ring of polynomial expressions in the sequences
is an ordered domain, since any nonzero expression is eventually
strictly signed. Its ordered fraction field $K$ now supplies coefficients
of a simultaneous formal solution. Each coefficient equation was imposed
eventually, and the finitely many disjunctions of signs persist.

Use the fraction field $L$ of $K[[\xi_1,\xi_2]]$, ordered by embedding
in an iterated Laurent field with positive infinitesimal variables.
A strict sign at the origin is the sign of the corresponding series
in $L$. Take the tuple of unknown series with the ordinary phase
derivatives and apply Lemma~\ref{lem:real} to the finitely many strict
tests, selecting a true disjunct when necessary. For its homomorphism
$\varphi$ the map
\[
 f\longmapsto \sum_{\alpha\in\mathbb N^2}
       \varphi(D^\alpha f)\frac{\xi^\alpha}{\alpha!}
\]
is a differential homomorphism by the product rule. All equations are
autonomous differential identities with rational coefficients.
The resulting real formal solution preserves them and the tests at
zero, contradicting the formal impossibility. In particular this
step does not assume that countably many finitely satisfiable strict
inequalities have a simultaneous real solution.

Define $\Nm(q)$ by testing $j=3,4,\ldots$ with
Lemma~\ref{lem:signs} and returning the first infeasible index.
The argument gives termination and independence of the table and $B$.
At order greater than $N=\Nm(q)$ the osculating word therefore reduces
and every $W_i$ vanishes. The same unchanged-cut argument applies to
the osculating model, so reduction forces even $q\ge4$. Opposite line
or circle sides in that model are already excluded by convexity using
only the first two boundary derivatives, as in Section~\ref{sec:sharp}.
This proves the uniform order assertion of Theorem~\ref{th:period}
with $C^{N+1}$ pieces. No growth estimate for $N$ is needed.

\subsection{Comparing the two orders}
Assume now that the osculating word reduces. The complete supporting
lines and circles produce an identity of center germs by the explicit
shifts. A graph error of order $\rho_i$ changes the implicit position
only at order $\rho_i$ or higher. The tangent in \eqref{eq:mirror}
costs one derivative. Composing gives $\ell\ge\rho-1$, also for
infinite contact.

Here is the converse estimate. Fix one choice of directions $l$ in
\eqref{eq:W}. On the space of jets of order $N$, retain the incidence
and tangency equations, \eqref{eq:str} and the nonzero $V$ tests.
Omit the closing equation and the last failure test. Write
\[
 G=\sum_{|\alpha|\le N}|[\xi^\alpha](C_q-C_0)|^2,\qquad
 H=\sum_i W_i^2 .
\]
The infeasibility just proved gives $G=0\Rightarrow H=0$.
There is a computable $L$, uniform over this jet space, such that
locally on it
\begin{equation}\label{eq:powerbound}
                         H^L\le {\rm const}\,G .
\end{equation}
We give the elimination argument to distinguish the uniform exponent
from the local constant. For $b\ge1$ bound the jet norm by $b$ and
replace each strict test $p>0$ by $p\ge1/b$, retaining disjunctions.
These compact sets exhaust the space and each point has a relative
neighborhood in one of them. On such a set let $u(t)$ be the maximum
of $H$ subject to $G\le t$, using zero for an empty set. Compactness
gives $u(t)\to0$ as $t\downarrow0$. Its graph, with $b$ still a
parameter, is described by finitely many polynomial sign tests by
Lemma~\ref{lem:signs}, using negation for universal quantifiers.

Fix $b$ and discard identically zero polynomials in this description.
At each graph point with $t>0$ one of the remaining polynomials
$P(t,u)$ vanishes, since otherwise the graph would contain an open set.
Remove any common power of $t$ from $P$. Then $P(0,u)$ is a nonzero
polynomial. At a zero near the origin,
$|P(0,u)|\le C t$, while $|P(0,u)|\ge c |u|^a$ for small $u$, with
$a$ the order of $P(0,u)$ at zero. The case $a=0$ gives no such zeros
sufficiently near the origin. Taking $L$ to be at least one and at
least all the degrees in $u$ before specializing $b$, over all
direction choices, proves \eqref{eq:powerbound} for small $G$.
Compactness handles the rest. This prescription computes $L$ using
only $q$.

For comparison, the effective \L ojasiewicz inequality of Basu and
Mohammad-Nezhad \cite[Theorem~2.2]{BN} allows the explicit choice
$L=64^{2(n+7)}$ once $N$ is known. Indeed there are
$n=(4q+2)\binom{N+2}{2}$ real jet coordinates. On each compact set
above the defining tests and the graphs of $G,H$ have degree at most
eight, since $W_i$ has degree four. A larger exponent is harmless
on a compact set.

Apply \eqref{eq:powerbound} to jets recentered at nearby initial
centers $\xi$ on the same physical itinerary. Here $C_0$ is the
initial center variable. All retained tests persist locally, and the
jets lie in one of the compact sets above. If $N<\ell<\infty$, Taylor
expansion gives $G=O(|\xi|^{2(\ell-N)})$. At a hit of minimal finite
contact, write the two graphs in tangent coordinates. A first
difference $a x^\rho$, $a\ne0$, gives a first curvature difference
$a\rho(\rho-1)x^{\rho-2}$ up to orientation, since the slope vanishes
at zero and the model curvature is constant. Its derivative has
order $\rho-3$. The impact coordinate is submersive and the selected
direction has nonzero speed, so the order of $W_i$ in $\xi$ is
exactly $\rho-3$. Along a direction where its leading term is nonzero,
\eqref{eq:powerbound} gives $L(\rho-3)\ge\ell-N$.
For $\ell\le N$ the bound is automatic, and a flat return has
$\rho=\infty$ by Theorem~\ref{th:period}(1). This proves
Theorem~\ref{th:contact}.

\subsection{Near returns}
On a compact subset of the regular domain of $\B^q$, fix a smooth
distance on the section. At a fixed point of order $l\le N$ a scalar
component of the difference has a pure directional derivative of
order $l$ nonzero, by evaluating the nonzero homogeneous derivative
polynomial. Shrink a coordinate box to have that derivative of absolute
value at least $c>0$. In a line slice in the chosen direction a set
where $|g|\le\eta$ of length $m>0$ contains $l+1$ points separated by
at least $m/(3l)$, since each greedy choice removes length at most
$2m/(3l)$. The divided difference on these points is bounded by
$(l+1)\eta(3l/m)^l$ and equals the $l$th derivative somewhere divided
by $l!$, by subtracting the interpolation polynomial and applying
Rolle's theorem repeatedly. Hence $m=O(\eta^{1/l})$. Integrate over
the transverse coordinate and use local comparison of coordinate and
section distances. A finite cover of the compact fixed set suffices,
and away from the boxes the return distance has a positive minimum.
This proves the asserted bound with $N=\Nm(q)$. For analytic tables
the same argument takes the maximum of finitely many local orders on
the compact set. The ovals \eqref{eq:oval} also rule out a uniform positive exponent
for analytic tables at fixed even $q\ge4$. At a return of order $l$
the difference is bounded above by a constant times the $l$th power
of the coordinate distance. Thus the near-return set contains a disk
of radius $c_0\epsilon^{1/l}$, of measure at least
$c_1\epsilon^{2/l}$. The orders $l$ are unbounded.
This completes Theorem~\ref{th:period}.

\section{Counting the turns}\label{sec:spectrum}

At an arbitrary periodic state even the sign of the action is
unrestricted. At a reducible osculating word both the action and the
length can be read from a cyclic list of angles. We work in scaled
coordinates until the last step.

\subsection{Deleting a balanced block}
Keep the actual centers, impact points and sides, replacing the
mirrors by their osculating supports. The reflection law is unchanged.
Whenever a balanced block is removed, the cut centers on either side
agree. A join between the remaining hits is assigned the positive
counterclockwise angle on the common circle. Such a join need not be a
physical first flight. Its angle is strictly between $0$ and $2\pi$.
Indeed the two points cannot coincide, as then an outgoing velocity
would equal an incoming velocity at the same boundary point, contrary
to the solid side. This applies also when we close the removed block
on itself. On the original itinerary these assigned angles are exactly
the flight angles by the first-hit condition.

In a closed balanced block choose a common origin on the line of
height zero in parallel coordinates, or the common center of the circles.
The contribution
\[
              \sum_i(C_{i-1}-C_i)\times P_i
\]
is independent of translation of the origin, by closure. It vanishes
on the block. Indeed, opposite signs at a line have opposite horizontal
shifts at the same height. On a circle they give opposite cross products
at the same radius and distance of the centers from the origin. Deleting
blocks proves vanishing on the whole word. By cyclic summation in
\eqref{eq:action}, the action is therefore half the length.

For a single balanced block let $r_i$ be the argument of $P_i-C_{i-1}$
relative to the upward vertical for horizontal lines, or to the radius
vector $C_{i-1}$ from the common origin for circles. Use $-\pi<r_i<\pi$.
Transversality excludes $0$ and $\pm\pi$. The outgoing radius has
relative argument $-r_i$ in the outgoing frame, by the reflection
formulas of Section~\ref{sec:examples}. The frame at departure is the
frame at the next arrival. Opposite visits to a support give opposite
$r_i$, since the height or center distance is constant. Thus the
positive angle to the next hit is
\[
 r_i+r_{i+1}+2\pi\,\mathbf 1_{\{r_i+r_{i+1}<0\}},
\]
where no adjacent sum is zero. The total is $2\pi m$ with $m$ the
number of negative adjacent sums. A negative entry of maximum absolute
value forces two negative sums, and its positive mate forces two
positive ones. In particular a two-letter block cannot occur.

For a word with more than one block split off a balanced block and
close both parts. Only two joins are exchanged. The two sums of these
two angles agree modulo $2\pi$, since the starting and ending radii
on their common circle are the same two pairs in different matchings.
Both sums lie in $(0,4\pi)$, so the turn count changes by at most one
from the sum of the two counts. Induction gives $2\le m\le q-2$,
in fact $3\le m\le q-3$ whenever a proper balanced block is split off.
Rescaling gives \eqref{eq:spectrum}.

\subsection{Realizing every count}
Take the levels or radii of Section~\ref{sec:examples}. Each magnitude
$|r|$ is distinct, equal to $\arcsin a_j$ or to $\gamma_j$ there.
Relabel them in increasing order of magnitude. A signed index now
indicates the sign of $r$, so that a negative index gives a positive
shift in the cut coordinate $x$ used there. For $q=2k$, use the cyclic
list beginning with $-k,1$ and continuing with the pairs $j,-(j-1)$
in increasing order $2\le j\le k$. For example, at $k=4$ the list is
\begin{equation}\label{eq:cycle}
       -4,\ 1,\quad 2,-1,\quad 3,-2,\quad 4,-3 .
\end{equation}
We may reverse both signs of any label. Each adjacent sum takes its
sign from the larger magnitude. The two occurrences of $k$ decide
four edges, two negative. For $2\le j<k$, the occurrence originally
written $j$ decides two edges and the occurrence written $-j$ decides
none. Label $1$ decides none. Hence reversing any subset of the pairs
$2,\ldots,k-1$ gives every even count from $2$ to $2k-2$.
For $k\ge3$, interchange the \emph{magnitudes} assigned to $1$ and
$2$. Now the two occurrences of label $1$ decide one edge each,
label $2$ decides none and the larger labels are unaffected. This
gives all odd counts from $3$ to $2k-3$.

We check that the change of order does not introduce an early hit.
Draw a chord between the two occurrences of each label on the cyclic
list. The crossing graph is connected, since the chords for $j,j+1$
cross for $1\le j<k$. Thus no proper nonempty cyclic interval consists
of complete pairs. At a cut the set $S$ of labels seen exactly once
determines the coordinate $2\sum_{j\in S}\epsilon_j p_j$, where
$\epsilon_j$ is the sign of the first shift of label $j$ and $p_j$
is its positive size before doubling. Distinct cuts have distinct
sets, since equal sets would enclose complete pairs. They therefore
have distinct centers by the digit argument of Section~\ref{sec:examples}.
In the circular case the span of all cuts is at most $2\sum b_j<1.05$
before adjoining the two possible hit offsets, so there is no wraparound.

A hit at label $j$ has coordinate
$2\sum_{h\in H}\epsilon_h p_h+\epsilon_j p_j$, where $H$ is the
common part of the two adjacent cut sets. As before, an incidence
from any cut forces its set to be $H$ or $H\cup\{j\}$ by the digit
test. These are exactly the two adjacent cuts. In particular the two
hits on one support are distinct, since its two occurrences have
different adjacent pairs of cuts. The construction by disjoint islands
now applies unchanged. It gives an open set of primitive returns in
each case. The integer count is locally constant by continuity of the
flight angles.

\subsection{Prescribing the finite order}
In the parallel realization fix $l\ge2$ and take $2m>l+1$ in
\eqref{eq:oval}, using $m$ here just for the oval exponent. At one hit
only, shear the oval by
\[
                    (s,h)\longmapsto(s,h+\eta s^{l+1})
\]
with $\eta\ne0$ sufficiently small. All positions and tangents on the
reference itinerary persist. Transversality near each endpoint and
compact clearance elsewhere preserve first hits. The boundary is
analytic, with the same osculating lines and hence the same action.

In the changed chart the lower graph has leading term $\eta s^{l+1}$.
Relative to the line the position error has order at least $l+1$,
whereas the tangent angle changes by $(l+1)\eta s^l$ to leading order.
Rotating the tangent by an angle $\delta$ rotates the reflected unit
radius by $2\delta$ at fixed position, so the derivative in this angle
is nonzero. The linear part of the hit coordinate $s$ is nonzero by
submersivity. This gives a nonzero term of degree $l$ in the changed
center map. All other maps agree with the model through degree $l$,
and their invertible linear parts preserve the term under composition.
The model return is the identity, so the order is exactly $l$. This
completes Theorem~\ref{th:spectrum}.

\begin{cor}\label{cor:sublevel}
For every even $q\ge4$ and integer $l\ge2$, the local exponent $1/l$
for the measure of near returns at a return of order $l$ cannot be
increased uniformly over analytic tables, even at a fixed field and
a fixed one of the actions in \eqref{eq:spectrum}.
\end{cor}
\begin{proof}
The directional derivative argument in Section~\ref{sec:uniform}
gives the upper bound $O(\epsilon^{1/l})$ on a sufficiently small box.
In the preceding construction take the sheared hit first. Use coordinates
$(s,t)$ centered at the state, with $s$ its actual hit coordinate.
The displacement in center coordinates is
\[
             O\bigl(|s|^l+|(s,t)|^{2m-1}\bigr).
\]
Indeed the first reflection differs from the line reflection at the
same input center by $O(|s|^l)$, since the implicit change in position
is $O(|s|^{l+1})$ and the change in slope is $O(|s|^l)$. The subsequent
maps are locally Lipschitz and agree with their line models through
degree $2m-2$. Thus in every neighborhood the near-return set contains,
for small $\epsilon$, a rectangle of side lengths
$c\epsilon^{1/l}$ and $c\epsilon^{1/(2m-1)}$ for sufficiently small
$c>0$. Its measure is bounded below by a constant times the product.
Letting $m$ be arbitrarily large precludes any larger common exponent.
\end{proof}

\subsection{An obstruction from simple connectivity}\label{sec:topology}
In a single pencil the velocity on every flight has the same projection
on a suitable vector field at a given point. This determines a direction
in which the winding number can only decrease. We use this observation
also for a block closed by a fictitious arc.

\begin{cor}\label{cor:simple}
On a simply connected table a regular return with reducible osculating
word must use more than one pencil and satisfy
\[
                    q\ge12,\qquad 3\le m\le q-3
\]
in \eqref{eq:spectrum}. In particular, for $q=4,6,8,10$ such tables have
the order, nullity and near-return bounds of Theorem~\ref{th:period}(3)
with the same $\Nm(q)$, without convexity.
\end{cor}
\begin{proof}
For a physical closed path the winding number vanishes in the open
exterior of a simply connected table. Indeed for any such exterior
point we can round each impact inside its one-sided chart, producing
a loop in the table without changing the index.

\paragraph{Index of a closed block.}
Consider a closed balanced block in one pencil. Count crossings with
multiplicity, perturbing the counting segment or ray to miss all
vertices. For a directed segment from $X$ to $Y$, each crossing with
positive determinant of the segment direction and the flight velocity
contributes $+1$ to $I(X)-I(Y)$, where $I$ denotes the block index.
For a ray take $I(Y)=0$ at infinity. For
horizontal lines translate all centers to height zero. Since the
horizontal velocity is $-y$ at height $y$, the index is nonnegative
everywhere off the trace. Count upwards from positive height and
downwards from negative height, then use local constancy. At a positive
impact level the visit with solid below gives \emph{positive} index
just in the solid, and at a negative level the visit with solid above
does so. In fact the projection onto the horizontal axis has the same
nonzero derivative on both incident arcs at the hit. They give a graph
across the hit lying on the table side of the support locally, even
for a fictitious joining arc. Hence a ray from the solid sufficiently
near the hit has at least one crossing, and every crossing contributes
$+1$.

For concentric circles let $d$ be the common center distance from the
origin. At $r=|X|>0$ we have
\[
           X\times\dot X=X\cdot(X-C)=(r^2+1-d^2)/2 .
\]
Where this is positive count along the outward radial ray. Where it is
negative, $d>1$ and the index at the origin is zero. Indeed, on each
flight the argument relative to the center direction is a continuous
branch $\arg(d+e^{\im t})$ in $(-\pi/2,\pi/2)$. Summing the changes
gives the sum over hits of the incoming relative argument minus the
outgoing one. At a hit the arguments are $\sigma_i\alpha_i$ and
$-\sigma_i\alpha_i$, with $\sigma_i=\pm1$ and $0<\alpha_i<\pi/2$.
Thus $2\pi I(0)=\sum_i2\sigma_i\alpha_i=0$ by balance.
Counting along the inward segment gives $I(X)-I(0)$, again with
positive crossing signs. Local constancy
covers the exceptional radii off the trace. Just as for lines, the
index is positive near a hit on its solid side if the solid is inside
for positive angular velocity, or outside for negative angular velocity.
Here the polar angle is the local graph coordinate. Since the wall
and its osculating support have the same tangent, we can in each case
use any sufficiently small open sector strictly on their common
solid side. No arc of the wall has to coincide with the support.

Call the visits giving this positive crossing count \emph{selected}.
At every support except possibly one, one visit of each opposite pair
is selected. The exception is the level or radius where the projection
vanishes. A balanced block must use at least two supports, since on a
single support there would be adjacent inverse visits. Thus some hit
is selected. This excludes the whole path being in one pencil, and
the stronger turn bounds follow from the proper splitting in
Section~\ref{sec:spectrum}.

\paragraph{Two blocks joined on a circle.}
If $q<12$, deleting a first balanced block and closing the remainder
gives two single-pencil blocks of lengths $4$ and either $4$ or $6$.
Indeed each part has at least four hits, and a part shorter than eight
cannot split again. In the cyclic order each part is contiguous.
The two added closing arcs and the two replaced flights are all on a
common unit circle bounding a disk $D$. Outside $\overline D$ the index
of the physical path equals the sum of the two block indices, since
the difference of the oriented paths is a cycle on that circle.
Both summands are nonnegative.

We show that the four-hit block has a selected hit at distance at least
one from the center of $D$.
Number its hits in order from the added join. The two supports alternate and visits two apart have
opposite signs. Indeed, there must be two opposite pairs on distinct
supports and neither pair can be adjacent, even across the join. If either end is selected we are done.
We show that in all other cases one of the middle hits works.

In the parallel case put the center of $D$ at zero. If the first and
last signed half-shifts are $a,b$, the four shifts divided by two are
$a,-b,-a,b$. The middle abscissae are $2a-b,a-2b$. The two squared
distances to zero minus one are $4a(a-b),4b(b-a)$.
If $|a|\ge|b|$, the first expression is nonnegative and the second
support is nonexceptional, since only height zero gives half-shift of
magnitude one. Thus hit two is selected. If $|b|>|a|$, use hit three.

In the concentric case put the center of $D$ at $(d,0)$ relative to
the pencil origin. Write $A,B'$ for the arguments of the first and
last positions relative to their respective incoming center directions,
in $(-\pi,\pi)$. The four signed half-advances are $A,-B',-A,B'$.
The middle positions have arguments $2A-B'$ and $A-2B'$.
By the cosine rule the corresponding squared distances to $(d,0)$
minus one are
\[
 4d R_2\sin A\sin(A-B'),\qquad 4d R_1\sin B'\sin(B'-A),
\]
where $R_i$ is the radius at hit $i$. When $d>1$, both $|A|$
and $|B'|$ are less than $\pi/2$.
For $d\le1$ all angular velocities are positive, so both unselected
end visits have solid outside and negative half-advance.
Thus $|A-B'|<\pi$ in either case. An exceptional radius is possible
only for $d>1$, and then $R=\sqrt{d^2-1}$ uniquely maximizes the
magnitude of the half-advance, since it minimizes
$(R+(d^2-1)/R)/(2d)$. If $|A|\ge |B'|$, the first displayed quantity
is nonnegative and the second support is nonexceptional, so hit two
is selected. Otherwise the second quantity is nonnegative and hit
three is selected.

Finally, if the selected hit lies on $\partial D$, its support cuts
$\partial D$ transversely. Each of the two supports already has a
transverse intersection with this circle at an end of the block, so
every intersection is transverse. There is therefore an open sector
in the exterior of the table, strictly on the solid side and outside
$\overline D$, arbitrarily near the selected hit. Taking a point of
this sector off both traces gives positive total
index, a contradiction. The order assertion now follows from
Theorem~\ref{th:contact}, and the curve and sublevel arguments of
Sections~\ref{sec:sharp} and \ref{sec:uniform} apply.
\end{proof}

\section{Positive measure without interior}\label{sec:density}

We prove Theorem~\ref{th:density}. A smooth function can be flat on
a large closed set and vary across its gaps. Thus knowing that every
hit of a flat return has a circular or straight jet does not by itself
put a positive length of the wall on any one support. The additional
information is that the same support must occur twice.

\subsection{Two positions on the same support}
At a flat $q$-return fix a sequence of balanced block deletions and
pair the opposite visits within each deleted block. For any such pair
$i,j$, let $s_i,s_j$ be regular local coordinates of the two hits
as functions of the initial center. We claim that
\begin{equation}\label{eq:rank}
                  \dd s_i\wedge\dd s_j
             \quad\text{has nonzero Taylor series.}
\end{equation}
It suffices to work on the supporting lines and circles, since all
jets agree with those of this model. Previously erased blocks have
identity center maps, so the remaining positions are unchanged as
germs. Use the incoming center at the start of the block as coordinates.
On lines take the horizontal coordinates of the hits, and on circles
take local lifts of their polar angles. The two coordinates have the
same coefficient one on the horizontal center coordinate or the
center angle. Their difference is a sum of full signed shifts between
them, up to an additive multiple of $2\pi$ in the circular case.
Indeed the two endpoint half-shifts cancel by opposition.

For lines this difference is $2\sum_c n_c\sqrt{1-(v-c)^2}$ for integers
$n_c$. For circles its exponential with factor $\im$ is
$\prod_R\lambda_R^{n_R}$, with the multipliers of Section~\ref{sec:alg}.
A constant is possible only with all exponents zero. By the independence
in \eqref{eq:quad}, one may conjugate just one square root, or invert
just one multiplier, fixing all the others. Indeed a proper subgroup
of the product of the sign groups would be killed by a nonzero linear
character, making a nonempty product of the radicands square. In the
circle case each multiplier has infinite order. Zero exponents would
give the same point with opposite solid sides, which is impossible.
Hence the difference is a nonconstant analytic function of the other
center coordinate ($v$ or $d$). Its derivative has nonzero Taylor
series, proving \eqref{eq:rank} even at a critical value.

\subsection{Density on the boundary and in the section}
Nonflat periodic points are covered by countably many curves by the
argument of Section~\ref{sec:sharp}. At flat points the same argument,
applied to the scalar Jacobian in \eqref{eq:rank} wherever it vanishes,
discards a null set for each possible paired choice. There are finitely
many choices per itinerary and a countable atlas suffices. On the
remaining charts the two impact parameters of a pair are local
coordinates.

Map each boundary parameter to its unoriented osculating support, viewed
as the projective class of \eqref{eq:osc}. This map is continuous on
each smooth piece. Only countably many fibers can have positive length,
by $\sigma$-finiteness. In the product of two parameter intervals the
set where the supports agree outside this countable list has measure
zero by Fubini, since each vertical section has length zero. For the
listed fibers, almost every point of each is a density point by the
Lebesgue density theorem. Pulling back in the two impact coordinates
proves the necessary assertion, since each hit belongs to a pair.

Conversely, suppose all hits of a return with reducible osculating
word are density points of the specified fibers. Nearby actual hits
depend submersively on the initial state. The preimage of each fiber
has density one there, by using the impact parameter as one coordinate
in a smooth chart. The same holds for the finite intersection. On it
every hit is on the prescribed support with the prescribed tangent
and side, the latter by continuity. The selected transverse branches
are the model branches by local uniqueness. Their composition fixes
the center by reduction and hence fixes the state by the incoming chart.
For least period $q$ we may shrink the neighborhood to exclude earlier
returns by continuity. This proves sufficiency.

\subsection{A smooth example}
In the parallel example replace the islands by small ellipses, each
tangent to its intended line from the solid side, with unequal axes.
In local coordinates let $h=g(s)$ be the lower analytic graph of an
ellipse near its contact at zero, with $g(0)=g'(0)=0$. In an interval
$[-a,a]$ strictly inside this chart choose a closed nowhere dense
perfect set $K$ containing the endpoints and having density one at
zero. For instance, on each interval $[2^{-j-1}a,2^{-j}a]$, $j\ge0$,
retain a Cantor set containing its endpoints and losing at most the
fraction $2^{-j-2}$ of its length. Reflect and adjoin zero. The
geometric tail bound gives the asserted density.

Replace $g$ by zero on $K$ and on each gap $(u,v)$ by
\[
                   g(s)\exp\!\left(-\frac1{(s-u)(v-s)}\right).
\]
On each of the two adjacent outer intervals join zero to the original
graph by multiplying $g$ by a smooth step flat at both ends and
analytic inside, for instance $b(t)/(b(t)+b(1-t))$ with $b$ from
Section~\ref{sec:examples} and $t$ increasing affinely from zero to one
away from $K$. The replacement is smooth and flat on $K$. Indeed each
fixed derivative on a gap is bounded by a constant times a fixed power
of $1/((s-u)(v-s))$ times the same exponential, hence tends uniformly
to zero at the closed set. Successive differentiation there follows
by the mean value theorem. The new graph lies between zero and $g$,
so the first-hit argument is unchanged.

Each reference hit is now a density point of its line fiber. The
primitive return set has positive measure by sufficiency. No island
contains a line or circle arc. On a gap or joining interval such an
arc would extend by analyticity to the whole interval, where flatness
at one end forces a line, contrary to positivity inside. The rest of
the ellipse has nonconstant curvature and $K$ contains no interval.
Only the outer circle supplies actual circular arcs, all with the same
side. The open-set assertion of Theorem~\ref{th:period} excludes an
open set of returns. This finishes Theorem~\ref{th:density}.

\newpage
\section*{Scope of verification}

\paragraph{Formal verification.}
For Theorem~\ref{th:period}(2), Lean~4 proves that there are no regular
one-returns. For the disk $|X|<r$ with $0<r<R_L$ it proves that the
section and flow dimensions are one and two for every $q\ge2$.
Translation gives the same dimensions for any disk of that radius.
It also proves primitive disk itineraries, center cycles on the
complete supports of Section~\ref{sec:examples} and the arithmetic
separation of the cuts.
The passage from those supports to a smooth table with prescribed
first hits and the action calculation are analytic. Additional results
include the common-unit argument under coprimality, special polynomial
invariants, and parity and sign counts assuming a reduction.
For general tables the formal dimension bounds assume a curve cover
and the nullity statement concerns the center image. The chartwise Liouville
measure argument is given here. No full theorem in the introduction
is claimed as formalized. In particular the divisor classification,
formal-path theorem, general finite-order and measure results, and
Theorems~\ref{th:contact}--\ref{th:density} rely on the proofs above.

\paragraph{Computational verification.}
For $2\le k\le6$ the companion script \texttt{verify/verify.py} checks
the two lists in Section~\ref{sec:examples} by exact arithmetic,
including all hit-to-circle incidences, separation from every nonincident
circle and the scaled action $\pi k$. It samples one displaced center
per itinerary and two auxiliary four-hit configurations on $15\times15$
grids with 200 samples per flight. Continuous first-hit clearance is
proved in Section~\ref{sec:examples}. For the decagon, bisection
numerically brackets a sign change between $r=1.1$ and $r=2$, with
$r=1$ evaluated separately as a grazing limit.

The five quartic Galois computations are arithmetic examples over
$\mathbb Q$ at $(3/5,7/11)$. Proposition~\ref{prop:group} proves the
geometric group assertion. Symbolic checks cover both invariant
coordinates in \eqref{eq:shift}, the equal-pole projective map, the
local discriminants, the reflection differential and \eqref{eq:extreme}.
For Appendix~\ref{app:direction} the script derives \eqref{eq:Xi} and
checks the two $a=2$ rows, the spiral coefficients $E_3,E_4,E_5$ and
the mixed derivative of \eqref{eq:spiral}. The script also tests a stronger square-freeness property
than the nonsquareness needed in Section~\ref{sec:four}. None of the
proofs depends on these checks.

\appendix
\section[Single reflections and rational direction fields]
{Single reflections and rational direction fields}
\label{app:direction}

The proof of Theorem~\ref{th:words} uses only the two offset identities
\eqref{eq:offsetfield} and Lemma~\ref{lem:direction} in the common
direction case. Here we derive the stronger invariance equation for
one reflection and examine its Laurent coefficients. The calculation
explains why a logarithmic spiral survives the first two orders.

\subsection{From the switched comparison to one reflection}
Retain the hypotheses of Section~\ref{sec:two} up to
\eqref{eq:offsetfield}, with $\Xi$ the common rational direction on the
offsets of both $A$ and $M$.

At a generic center the tangent direction determines the unit normal up
to two choices, the position by subtracting that normal, and the graph
slope. All later jets are algebraic over these data, since the slope is
algebraic over the two position coordinates by the dimension count
(the tangent data through first order are finite over the center).
Differentiate its separable equation along the graph, then iterate.
Choose the input $A$ tangency in \eqref{eq:switched} with the comparison
as background. The pole, graph restoration and near-root switch in
Lemma~\ref{lem:compare} apply whenever the image of the input tangent
curve has both coordinates moving and is not a unit circle. Those were
the only uses of algebraicity of the change before the descent step.
These two conditions hold here. To see this, use a local first integral
$y$ of the nonsingular rational direction field, so its curves are
$y=\mathrm{constant}$. Such coordinates follow by solving the formal
first-order graph equation with varying initial ordinate, recursively
in the graph parameter. At a generic $M$ tangency take $y=0$ on its
offset by \eqref{eq:offsetfield} and absorb a unit into the fold
parameter so that $y=r^2$. The projected images under $T^2$ of
$x\mapsto(x,r)$ at $r=0$ give the original immersed offset, which is
nonisotropic and has squared curvature different from one generically.
The corresponding nonzero derivative and curvature tests persist
for generic $r$. This representation is generic for the comparison by
the two-near-mark argument. The input tangent data impose no additional
transcendence conditions, being algebraic over the input center, and
their integral curve is uniquely determined by $\Xi$.

It follows that the limiting output mark is tangent to its restored
graph. To see that its direction is $\Xi(C_+)$, clear denominators in the two
offset identities for the individual graph before specializing.
More explicitly take the numerator of the direction equation at
$P+n$ modulo $n\cdot t=0$, $n\cdot n=1$. Both coefficients in the
basis of the quadratic normal choice vanish since both signs satisfy
it. The identities specialize at a regular graph projection and a
nonisotropic tangent. The output center is generic, so the plane
denominator is nonzero. This proves invariance under $T^2$. On the
cover the lifted distribution is $\ker\dd r$ off the fold and extends
regularly there. Unipotence from Section~\ref{sec:switch} gives invariance
under $T$, hence under one reflection.

Conversely, invariance under one reflection forces both offset
identities directly. In \eqref{eq:D} let $c\to0$ with $h\to\pm1$.
At either ordinary tangency the upper right entry has a simple pole
with nonzero leading coefficient. If the field had a nonzero normal
component there, its image would tend to the tangent. The two centers
coalesce at a generic point of the plane, so the field itself would
have to be tangent, a contradiction.

\subsection{Laurent orders and the spiral calculation}\label{sec:orders}
Write $X=W,Y=\bar W,t=\tau,D=\dd\tau/\dd Y$ and $u=1/z$. Put
$L=\Xi(X+z,Y+1/z)$ and $R=\Xi(X-t/z,Y-z/t)$. Solving
$\dd w=L\,\dd\bar w$ gives $\dd z=z^2(L-t)\dd Y/(z^2+L)$.
Substitution in \eqref{eq:mirror}, or cross multiplication before
division, gives
\begin{equation}\label{eq:Xi}
 R=\frac{t^2(tz^3-Dz^2+t(2L-t)z-DL)}
 {z(Dz^3+t(2t-L)z^2+DLz+t^2 L)} .
\end{equation}
Here $D\ne0$ since the graph is nonalgebraic. Expand
$\Xi(x,y)=\sum_{j\ge0}\phi_j(y)x^{a-j}
=\sum_{j\ge0}\psi_j(x)y^{-a-j}$ at the respective infinities.
Reality gives $\psi_0=1/\overline{\phi_0}$, where the bar on a
one-variable function conjugates coefficients. The independence of
$X,Y$ ensures these leading coefficients do not disappear on substitution.

For $a\ge3$ the right side is asymptotic to $-2t^2z^{-2}$, of
different order from $z^{-a}$. For $a\le-1$ and for $a=0$ it is
asymptotic to $(t^3/D)z^{-1}$, again impossible. For $a=2$ the
leading equation is $\psi_0(X)=-2-1/\phi_0(Y)$, so both are constants.
Writing $p=\phi_0$ gives $\Re(1/p)=-1$. If $p=-1$ the next equation is
$t(2Y+\psi_1)=2X-\phi_1$. If $p\ne-1$ it is
\[
 (p+1)^2D=t(2pX+\phi_1)+t^2(2p(2p+1)Y+p^2\psi_1).
\]
Neither case needs division by a possibly vanishing next coefficient.
In the first case as in the second, a nonsquare $-\Xi$ gives iteration
on the quadratic normal cover, while a square gives either iteration
or \eqref{eq:reverse}, whose two extreme coefficients are incompatible.
Thus the two-offset proof excludes both cases, including any common
factor in the numerator and denominator of the formula for $t$.

For $a=1$ put $h=\phi_0$, $f=1/\psi_0$, $g=f'-f^2(1+\psi_1)$ and
$k=\phi_1+h'-h^2$, with derivatives in the respective single variables.
Matching $u,u^2$ in \eqref{eq:Xi} gives
\begin{equation}\label{eq:Q}
 \begin{aligned}
 D&=ht-ft^2,\qquad &Q(t)&=A t^2-2t+C=0,\\
 A&=Yf(X)+g(X),& C&=Xh(Y)+k(Y).
 \end{aligned}
\end{equation}
In this calculation $L=h/u+Xh+h'+\phi_1+O(u)$ and
$R=-tu/f+t^2u^2(\psi_1-f'/f^2-Y/f)+O(u^3)$.
Use $\partial=\partial_Y+t\partial_X+(ht-ft^2)\partial_t$.
If $Q\nmid\partial Q$ the common root is rational, so
$1-AC$ is a square in $\C(X,Y)$, explicitly $(At-1)^2$.
Even when this discriminant is a square, $-\Xi$ is \emph{not} a
square on the center plane, since its order at $x=\infty$ is $-1$.
The two conjugate normal translations of Lemma~\ref{lem:direction}
therefore apply and exclude this entire case.

For $Q\mid\partial Q$ write $\partial Q=(Ut+V)Q$. This includes
an identically double root, since differentiation preserves one
copy of the repeated linear factor and the root satisfies the differential
equation. Comparing coefficients gives
\[
 U=A_X/A-2f,\qquad V=C_Y/C,\qquad
 UC-2V=-h,\qquad VA-2U=3f+2Ah .
\]
Eliminating $U$ gives $V(AC-4)=3fC+2AhC-2h$.
At the divisor $C=0$ this forces $C_Y/C$ regular, hence $(k/h)'=0$.
More explicitly, if $-k/h$ is nonconstant the divisor is dominant in
both variables, so all the one-variable coefficients are regular
there, while $C_Y/C$ has a simple pole. A constant already gives
the conclusion. Eliminating $V$ gives
$U(AC-4)=6f+3Ah$, so the same argument at $A=0$ gives
$(g/f)'=0$. The translations agree by reality, since the second
Laurent expansion is the reciprocal of the conjugate first one,
so $\psi_1=-\overline{\phi_1}/f^2$ and $g=\overline{k}$.
Translate the origins to obtain $A=Yf,C=Xh$. Then
$XU=2h'/h^2-1$ is constant, say $b$. If $b=0$, $h'=h^2/2$
and by reality $U=f'/f-2f=-3f/2\ne0$. Otherwise
$3+2Yh-YV=-2b/(Xf)$ makes $Xf$ constant.
Writing $h=c/Y$, $f=\bar c/X$ in the coefficient equations gives
$c\bar c=1$, and $Q$ has double root $t=cX/Y$.

Here is an explicit higher-order obstruction for this last branch.
We have $\phi_1=c(c+1)/Y^2$, $\psi_1=-(c+1)$ and $D=(c-1)t/Y$.
Denote the numerator and denominator on the right of \eqref{eq:Xi}
by $N_*,D_*$. Set
\[
 E_j=\frac{Y^j}{(-t/Y)X^2c^2}\,[u^j]\big(u^4(N_*-RD_*)\big).
\]
To specify the coefficient calculation completely, use
\begin{align*}
 L&=\sum_{i=0}^4 u^{i-1}(1+Xu)^{1-i}
       \sum_{l=0}^{4-i}\frac{\phi_i^{(l)}(Y)}{l!}u^l+O(u^4),\\
 R&=\sum_{i=0}^4\frac{(-tu)^{i+1}}{(1-tYu)^{i+1}}
       \sum_{l=0}^{4-i}\frac{\psi_i^{(l)}(X)}{l!}(-tu)^l+O(u^6).
\end{align*}
First $E_3=cX\psi_2+Y^3\phi_2-c(c+1)^2$.
Thus $cX\psi_2=\alpha$ and $Y^3\phi_2=c(c+1)^2-\alpha$
with $\alpha$ constant. Multiplying out at the next order gives
\[
 E_4=-c^2X^2\psi_3+Y^4\phi_3-c(c+1)^3
            +(c+1)\alpha XY+3(c+1)\alpha .
\]
For $c\ne-1$ this forces $\alpha=0$. Write
$Y^4\phi_3=c(c+1)^3+\beta$ and $c^2 X^2\psi_3=\beta$.
Keeping $\beta$ free gives
\begin{equation}\label{eq:spiral}
 \begin{aligned}
 E_5={}&Y^5\phi_4(Y)+c^3X^3\psi_4(X)-c(c-1)(c+1)^2X^2Y^2\\
       &-2(c+1)\beta XY-4(c+1)\beta-c(c+1)^4 .
 \end{aligned}
\end{equation}
Since $X,Y$ are independent, the mixed derivative eliminates both
unknown one-variable terms and all terms involving $\beta$, giving
\[
 \partial_X^2\partial_Y^2 E_5=-4c(c-1)(c+1)^2 .
\] The possibilities $c=1,-1$ give a line and a circle,
respectively, by integrating $\dd X/\dd Y=cX/Y$, and $c=0$ is excluded.
This verifies directly the fifth-order obstruction.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}